\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi
\usepackage{booktabs}
\usepackage[final,expansion=false]{microtype}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Generating intervals and stably free ideals at fixed abelianization},
  pdfauthor={Fereydoun Memarzanjany},
  pdfkeywords={free-by-cyclic groups, primitive elements, Fox calculus, skew Laurent polynomial rings, stably free ideals, marked generation},
  pdfcreator={},
  pdfproducer={}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\AAf}{\mathbb{A}}
\newcommand{\PP}{\mathbb{P}}

\newcommand{\ab}[1]{[#1]}
\newcommand{\wrd}[1]{\mathtt{#1}}
\newcommand{\gen}[1]{\langle #1 \rangle}
\newcommand{\Iaug}{\mathcal{I}_{\mathrm{aug}}}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Inn}{Inn}
\DeclareMathOperator{\IA}{IA}
\DeclareMathOperator{\Frac}{Frac}
\DeclareMathOperator{\lc}{lc}
\DeclareMathOperator{\mr}{mr}
\DeclareMathOperator{\rk}{rk}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\PSL}{PSL}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\Ann}{Ann}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\Prim}{Prim}
\DeclareMathOperator{\red}{red}

\DeclareMathOperator{\im}{im}

\begin{document}

\title[Generating intervals and stably free ideals]{Generating intervals and stably free ideals\\at fixed abelianization}
\author{Fereydoun Memarzanjany}

\date{January 2, 2027}

\begin{abstract}
We fix an automorphism $S$ of the free group $F$ of rank five, an abelianization class and the induced skew Laurent ring $R$ over $A=\mathbb Z[\mathbb Z^5]$. For every integer $N\ge11$ we construct primitive words $w$ in this class whose shortest interval of consecutive translates generating $F/F''$ has length $N$. Their Fox vectors give cyclic presentations of the same module $T=A^5$. The kernels are nonfree left ideals $I_w$ with $I_w\oplus R^2\cong R^3$. Their abstract isomorphism classes determine $N$ and the generating lengths of the chains modulo every prime. Outside a finite exceptional set depending only on $N$, any finite prescription of reduced lengths in $\{10,\dots,N\}$ admits infinitely many pairwise nonisomorphic such ideals. Two coboundary lists starting together have threshold $N-1$. Three conjugates can generate every quotient of the mapping torus modulo $\gamma_j(F')$, $j\ge2$, while freely generating a proper subgroup.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Over $\ZZ[u_1^{\pm1},\dots,u_r^{\pm1}]$ every finitely generated projective module is free, by Swan's Laurent polynomial theorem over a principal ideal domain \cite[Theorem~1.1]{Sw78}. For the polynomial case see Quillen and Suslin \cite{Qu76,Su76}. Twisting the Laurent variable by an automorphism can change the answer. Artamonov \cite[\S2, Theorem~1, Lemma~4 and Theorem~2(II)]{Art83} constructed infinite families of pairwise nonisomorphic stably free left ideals over solvable group rings and distinguished them by reduction modulo primes. Stafford \cite[Lemma~2.8 and Theorem~2.12]{St85} gave another existence proof for nontrivial stably free right ideals. Harlander and Jensen \cite[Theorem~1.1 and pp.~2167--2168]{HJ06} used additivity of Laurent width to study an exotic relation module for a Baumslag--Solitar group. For higher ranks and applications to two-complexes see Nicholson \cite[Theorems~A and~B]{Ni26}.

In combinatorial group theory, cyclic presentations of skew Laurent modules arise naturally from the abelianized Fox calculus \cite[pp.~547--551]{Fox53} of a free-by-cyclic group $G = F \rtimes_S \gen{\tau}$. When the induced abelianization matrix $B = S_{\mathrm{ab}} \in \GL_r(\ZZ)$ satisfies $\det(I_r - B) = \pm 1$, one has $G' = F$, $G'' = F'$, and $G''' = F''$. Each word $w \in F$ whose consecutive translates $w, S(w), \dots, S^{m-1}(w)$ generate the free metabelian quotient $M = F/F''$ makes its abelianized Fox derivative $D(w) \in T = A^r$ a cyclic generator of $T$ over $R = A[t^{\pm1};\sigma]$, presenting $T \cong R/I_w$ as the fixed cokernel of a left ideal inclusion $I_w \hookrightarrow R$.

Two questions motivate the present paper. First, if we hold the ambient ring $R$, the Fox cokernel $T$, the requirement that $w$ be a \emph{primitive} element of $F$ (a member of some free basis of $F$), and its abelianization class $\ab{w} \in F_{\mathrm{ab}} \cong \ZZ^r$ all fixed, which integers $N$ occur as the exact first length at which $N$ consecutive $S$-translates of $w$ generate $M$, and does the abstract left $R$-module isomorphism class of $I_w$ remember $N$? Second, if we additionally fix the exact integral generating length $N$, can infinitely many pairwise nonisomorphic nonfree stably free left ideals $I_w$ still occur at that single length $N$?

We obtain every length $N \ge 11$ and fixed-length infinitude for a specific unimodular rank-five free-by-cyclic group $(G,\tau)$. On the group-theoretic side, we determine the exact common-start coboundary generation threshold $N-1$ across the entire lower-central tower $\{F/\gamma_j(F')\}_{j \ge 2}$ of the derived subgroup, deduce that every quotient $G/\gamma_j(F')$ ($j \ge 2$) has meridional rank $3$, and show that the three witnessing conjugates $\tau, w\tau w^{-1}, w^{-1}\tau w$---and even the bi-infinite family $\{w^i \tau w^{-i}\}_{i \in \ZZ}$---can simultaneously generate a proper free subgroup of $G$ while preserving the exact Fox vector $D(w)$ and left ideal $I_w$.

\subsection{The marked group and main results}\label{subsec:results}

Let $F = F(a,b,c,d,e)$ be the free group on the ordered five-element basis $(a,b,c,d,e)$. Throughout, for any group $H$, we write $\Inn(g)(x) = g x g^{-1}$ and $[x,y] = x y x^{-1} y^{-1}$, and define the lower central series by $\gamma_1(H) = H$ and $\gamma_{j+1}(H) = [H, \gamma_j(H)]$ for $j \ge 1$. In compact word strings typeset in monospaced font, uppercase letters $\wrd{A},\wrd{B},\wrd{C},\wrd{D},\wrd{E}$ denote the inverses $a^{-1},b^{-1},c^{-1},d^{-1},e^{-1}$.

\begin{definition}\label{def:model}
Define the automorphisms $\beta, P, S \in \Aut(F)$ on the ordered basis $(a,b,c,d,e)$ and the associated marked free-by-cyclic group $G$ by
\begin{equation}\label{eq:automorphisms}
\beta = (b,\,c,\,d,\,e,\,d a^{-1}), \quad P = \beta^2 = (c,\,d,\,e,\,d a^{-1},\,e b^{-1}), \quad S = \Inn(a^{-1} b^{-1}) \circ P,
\end{equation}
and
\begin{equation}\label{eq:semidirect}
G = F \rtimes_S \gen{\tau}, \qquad \tau x \tau^{-1} = S(x) \quad (x \in F).
\end{equation}
Here $\beta^{-1} = (e^{-1} c,\,a,\,b,\,c,\,d)$ and $P^{-1} = (d^{-1} b,\,e^{-1} c,\,a,\,b,\,c)$, while $T_0 = b a \tau \in G$ satisfies $T_0 x T_0^{-1} = P(x)$ for all $x \in F$. Let $\ab{x} \in F_{\mathrm{ab}} = F/F' \cong \ZZ^5$ denote the abelianization of $x \in F$ in the standard basis $(\ab{a},\ab{b},\ab{c},\ab{d},\ab{e})$, let $M = F/F''$ be the free metabelian group of rank five, and let $B = S_{\mathrm{ab}} = P_{\mathrm{ab}} \in \GL_5(\ZZ)$ so that $\ab{S(x)} = B\ab{x}$ as column vectors. Direct expansion gives
\begin{equation}\label{eq:charpoly-and-orbit}
\det(t I_5 - B) = t^3(t - 1)^2 - 1, \qquad \det\bigl(\ab{ba},\,B\ab{ba},\,B^2\ab{ba},\,B^3\ab{ba},\,B^4\ab{ba}\bigr) = 1.
\end{equation}
Setting $t = 1$ in \eqref{eq:charpoly-and-orbit} yields $\det(I_5 - B) = -1$, whence $G_{\mathrm{ab}} = G/F \cong \ZZ$, $G' = F$, $G'' = F'$, and $G''' = F'' = \gamma_2(F')$. For any group $\Gamma$ and marked element $m \in \Gamma$, the \emph{meridional rank} $\mr(\Gamma,m)$ is the least integer $k \ge 0$ such that $\Gamma$ is generated as a subgroup by $k$ conjugates of $m$ (or $\infty$ if no finite set of conjugates generates $\Gamma$); allowing inverse conjugates yields the same minimum.
\end{definition}

Let $A = \ZZ[\ZZ^5] = \ZZ[u_1^{\pm1},\dots,u_5^{\pm1}]$ be the integral group ring of $F_{\mathrm{ab}} \cong \ZZ^5$, written multiplicatively with monomials $u^x = u_1^{x_1}\cdots u_5^{x_5}$ for $x = (x_1,\dots,x_5)^{\mathsf{T}} \in \ZZ^5$. Equip $A$ with the ring automorphism $\sigma \in \Aut(A)$ defined by $\sigma(u^x) = u^{Bx}$, and form the skew Laurent polynomial ring
\begin{equation}\label{eq:skew-laurent}
R = A[t^{\pm1};\sigma], \qquad t a = \sigma(a) t \quad (a \in A).
\end{equation}
Let $T = A^5$ be the free left $A$-module on the standard basis $e_1,\dots,e_5$ (written as column vectors over the commutative ring $A$), and let $D \colon F \to T$ be the abelianized left Fox derivation uniquely determined by $D(a_j) = e_j$ on $(a_1,\dots,a_5) = (a,b,c,d,e)$ and the cocycle rule
\begin{equation}\label{eq:fox-derivation}
D(xy) = D(x) + u^{\ab{x}} D(y), \qquad D(x^{-1}) = -u^{-\ab{x}} D(x) \qquad (x,y \in F).
\end{equation}
Because $D$ factors through $M = F/F''$ and $\{D(S(a_j))\}_{j=1}^5$ is an $A$-basis of $T$, the assignment $t D(x) = D(S(x))$ extends uniquely to an invertible $\sigma$-semilinear operator $t \colon T \to T$ satisfying $t(a v) = \sigma(a)(t v)$, making $T$ a left $R$-module. For any $v \in T$, any prime $p$, and any integer $m \ge 1$, set
\begin{equation}\label{eq:intervals-and-lengths}
\begin{aligned}
L_m(v) &= \sum_{i=0}^{m-1} A\, t^i v \subseteq T, \\
\ell(v) &= \min\{m \ge 1 : L_m(v) = T\}, \qquad
\ell_p(v) = \min\{m \ge 1 : L_m(\bar{v}) = T/pT\},
\end{aligned}
\end{equation}
with $\bar{v} = v \bmod pT \in T/pT \cong (A/pA)^5$ and the convention $\min \varnothing = \infty$. Define the coboundary map $h \colon F \to F$ by $h(x) = x S(x)^{-1} = x \tau x^{-1} \tau^{-1}$.

\begin{theorem}\label{thm:main}
For every integer $N \ge 11$, there exists a primitive element $w \in \Prim(F)$ with abelianization $\ab{w} = \ab{ba}$ satisfying the following properties:
\begin{enumerate}
\item \emph{(Consecutive generation.)} In the metabelian quotient $M = F/F''$, and more generally in $F/\gamma_j(F')$ for every $j \ge 2$, any $N$ consecutive $S$-translates $S^{k_0} w, S^{k_0+1} w, \dots, S^{k_0+N-1} w$ ($k_0 \in \ZZ$) generate the group, whereas no $N-1$ consecutive $S$-translates generate $M$. Equivalently, $\ell(D(w)) = N$.
\item \emph{(Common-start coboundary arms.)} Fix any common starting index $k_0 \in \ZZ$. For each integer $m \ge 1$ and each $j \ge 2$, the combined two-arm list
\begin{equation}\label{eq:common-arms}
S^{k_0+i} h(w), \quad S^{k_0+i} h(w^{-1}) \qquad (0 \le i < m)
\end{equation}
generates $F/\gamma_j(F')$ if and only if $m \ge N-1$. At the threshold $m = N-1$, either one of the two arms in \eqref{eq:common-arms} may be truncated to its first five terms ($0 \le i < 5$) without losing generation of $F/\gamma_j(F')$ for all $j \ge 2$.
\item \emph{(Meridional rank vs.\ ambient freeness.)} For every $j \ge 2$, the quotient $G/\gamma_j(F')$ has meridional rank $\mr(G/\gamma_j(F'), \bar{\tau}) = 3$, witnessed simultaneously across the separating sequence $\{G/\gamma_j(F')\}_{j \ge 2}$ by the triple $\{\tau, w\tau w^{-1}, w^{-1}\tau w\}$. Moreover, keeping $w$ primitive with the exact same Fox vector $D(w) \in T$, one can arrange that the entire bi-infinite family $\{w^i \tau w^{-i}\}_{i \in \ZZ}$ freely generates a proper free subgroup of $G$.
\end{enumerate}
\end{theorem}

\begin{theorem}\label{thm:ideals}
For every primitive word $w \in \Prim(F)$ constructed in Theorem~\ref{thm:main}, the left $R$-linear evaluation map $\varepsilon_w \colon R \to T$, $f \mapsto f D(w)$, is surjective, and its kernel $I_w = \ker(\varepsilon_w)$ has the following properties:
\begin{enumerate}
\item \emph{(Stably free rank-one structure and recovery of lengths.)} The left ideal $I_w$ is nonfree and satisfies
\begin{equation}\label{eq:schanuel-iso}
I_w \oplus R^2 \cong R^3
\end{equation}
as left $R$-modules. The abstract left $R$-module isomorphism class of $I_w$ uniquely determines both the integral generating interval length $N = \ell(D(w))$ and the reduced chain generating length $\ell_p(D(w))$ for every prime $p$.
\item \emph{(Prescribed prime profiles and infinitude at every fixed $N \ge 11$.)} For each integer $N \ge 11$, there exists a finite set of exceptional primes $E_N$ depending only on $N$ such that, for any finite set of primes $\mathcal{P}$ disjoint from $E_N$ and any function $\nu \colon \mathcal{P} \to \{10,11,\dots,N\}$ attaining the value $N$ at least once, there exists a primitive word $w \in \Prim(F)$ with $\ab{w} = \ab{ba}$, $\ell(D(w)) = N$, and $\ell_p(D(w)) = \nu(p)$ for all $p \in \mathcal{P}$, for which all assertions of Theorem~\ref{thm:main} hold. Adjoining one auxiliary prime outside $E_N \cup \mathcal{P}$ with prescription $N$ removes the requirement that $N \in \im(\nu)$ on $\mathcal{P}$. There are infinitely many pairwise nonisomorphic kernels even after imposing any one such finite prescription. Consequently, at every fixed integer $N \ge 11$, infinitely many pairwise nonisomorphic left $R$-ideals $I_w$ occur with fixed cokernel $T$, primitive origin, abelianization $\ab{ba}$, and integral generating length $N$.
\end{enumerate}
\end{theorem}

\subsection{Context, prior work, and open questions}\label{subsec:context}

We place Theorems~\ref{thm:main} and~\ref{thm:ideals} in relation to prior results and record the exact boundaries of what is proved here.

\emph{Stably free ideals over solvable group rings.} The ring $R = A[t^{\pm1};\sigma]$ is canonically isomorphic to the integral group ring $\ZZ[\ZZ^5 \rtimes_B \ZZ]$ of a torsion-free nonabelian polycyclic group. The subnormal series with successive factors $\ZZ^5$ and $\ZZ$ satisfies the hypotheses of Artamonov \cite[\S2, Theorem~2(II), p.~212]{Art83} over $\ZZ$. Since the group is nonabelian, the contrapositive gives infinitely many isomorphism classes of left ideals $P$ with $P\oplus R\cong R^2$. At most one class is free. In the direct construction of \cite[\S2, Theorem~1 and Lemma~4, pp.~210--212]{Art83} one may use a basis vector of $\ZZ^5$ and a conjugate independent of it, for instance $e_1$ and $Be_1$. That proof separates classes by reduction at primes. Stafford \cite[Lemma~2.8 and Theorem~2.12, pp.~71--72]{St85} gives a nontrivial stably free right ideal here. Inversion in the group exchanges sides. Likewise, additivity of Laurent exponent breadth in skew Laurent domains appears in Harlander and Jensen \cite[pp.~2167--2168]{HJ06}. We make no claim of priority for general existence of stably free ideals or for prime reduction. What is specific to Theorem~\ref{thm:ideals} is the simultaneous rigidity of the side constraints: every $I_w$ has the \emph{same} cyclic Fox cokernel $R/I_w \cong T$, arises from a \emph{primitive} free-group element $w \in \Prim(F)$ of fixed abelianization $\ab{ba}$, and achieves a \emph{single prescribed integral generating length} $N \ge 11$, while the width-defect invariant $\delta(I)$ of Section~\ref{sec:invariant} tracks both the unrestricted minimum Laurent width and the unit-leading minimum width across arbitrary left-module isomorphisms with asymmetric upper and lower degree shifts.

\emph{Existence at eleven and fixed-length infinitude at eleven.} An important methodological distinction underlies Theorem~\ref{thm:ideals}(2). Using the two seed words $w_1 = ba$ and $w_2 = r^{-1} a b r$ of Section~\ref{sec:local}, which span $T/pT$ at length $11$ in odd characteristic and characteristic $2$ respectively, an avoidance argument comparing a prime of prescribed reduced length $N$ against primes of reduced length at most $11$ immediately yields \emph{existence} of a primitive witness for every $N \ge 11$, but separates infinitely many ideal classes at fixed integral length only for $N \ge 12$. Lowering the fixed-length infinitude threshold to $N = 11$ requires separating two distinct dimension estimates in Section~\ref{sec:avoidance}: constructing a \emph{rational} specialization of exact length $m = 10$ requires only that the bad parameter closure in characteristic zero be \emph{proper} (codimension at least $1$, where $m - 9 = 1$ suffices), whereas the final \emph{integral} prime-avoidance sieve at length $N \ge 11$ requires bad parameter closure of codimension at least $2$ (supplied by $11 - 9 = 2$). Compare Poonen \cite[Theorem~3.1]{Po03} and Bodin and D\`ebes \cite[Corollary~1.3 and Theorem~1.5]{BD23} for multivariable coprime polynomial specialization; our elementary affine-line resultant step in Section~\ref{sec:avoidance} directly accommodates finitely many prescribed prime congruences where the auxiliary polynomials themselves may vanish.

\begin{remark}\label{rem:open-scope}
Several natural questions remain open:
\begin{enumerate}
\item \emph{Smaller integral lengths.} We prove no lower bound excluding $\ell(D(w)) \le 10$ for primitive words $w \in \Prim(F)$ with $\ab{w} = \ab{ba}$ (trivial $A$-rank bounds force $\ell(v) \ge 5$ for every cyclic vector $v \in T$). At $m = 9$ our distinct-character incidence bound $m - 9$ drops to $0$, and at $m = 10$ it equals $1$, obstructing the codimension-two integral sieve without ruling out shorter integral witnesses.
\item \emph{Stabilization rank and classification.} Equation~\eqref{eq:schanuel-iso} stabilizes $I_w$ by two free summands via a two-pivot presentation of $T$, implying $[I_w] = [R]$ in $K_0(R)$. Whereas Artamonov \cite[\S2, Theorem~1]{Art83} constructs nonfree projectives $P$ satisfying $P \oplus R \cong R^2$, we leave open whether $I_w \oplus R \cong R^2$ holds for the Fox kernels $I_w$, and whether $\delta(I_w)$ together with the prime profile $p \mapsto \ell_p(D(w))$ forms a complete isomorphism invariant among such ideals.
\item \emph{Common starting index and shortened arm.} In Theorem~\ref{thm:main}(2), requiring the two coboundary arms to share a common starting index $k_0$ is essential: Proposition~\ref{prop:coboundary-arms}(2) shows that shifting the second arm one step later lowers the equal-arm threshold from $N-1$ to $N-2$. We do not claim that the shortened five-term arm at $m = N-1$ is minimal.
\item \emph{Non-constructive global words and geometric independence.} Because the integral step chooses CRT lifts avoiding roots of an existential resultant, no explicit spelling of a successful global word $w$ is produced; neither seed word $w_1, w_2$ works integrally over $A$. In related work $(G,\tau)$ originally arose in connection with the $18$-crossing census knot $\wrd{18nh\_00000601}$ studied by Dunfield and Gong \cite[Table~5 and Theorem~5.14]{DG25}. The present paper works purely with the abstract algebraic model of Definition~\ref{def:model}. No knot diagram, four-dimensional slice disk identification, or resolution of the full marked meridional rank $\mr(G,\tau) \in \{3,4\}$ is used or claimed here.
\end{enumerate}
\end{remark}

\section{Methodology}\label{sec:methods}

This is a computer-assisted proof. The finite calculations needed for the argument are specified in Sections~\ref{sec:local}, \ref{sec:avoidance}, \ref{sec:free-and-perfect} and~\ref{sec:checks}. The source archive includes the elimination data and a reference implementation in Appendix~\ref{sec:replay}.

\subsection*{Human direction and AI tool contributions}
Fereydoun Memarzanjany directed the research project and set its scope and verification goals. The mathematical research, computation, writing and review used substantial AI assistance.

The following describes the contributions of the tools to this version.
\begin{itemize}
\item OpenAI GPT-6.3 Astra developed the Fox-chain construction, seed calculations, interpolation, finite quotient tests, ideal invariant and free-family argument in earlier investigations. The initial analysis gave existence from eleven and fixed-length infinitude from twelve. A subsequent Astra analysis used rational length-ten profiles to extend infinitude to eleven. Another Astra review checked the two arguments and distinguished simultaneous from staggered starts. Related presentation and diagram work also involved Anthropic Claude Opus~5.5.
\item Google Gemini~4 Carbon (high reasoning effort) synthesized the drafts, expanded the proofs, reviewed references and wrote a Python verification suite. A further OpenAI GPT-6.3 Astra (Max) review of that draft identified errors and prepared the present revision, including the corrected seed and example, certificate format, independent replay code, additional finite checks and citation corrections.
\end{itemize}

\subsection*{Scope of computational and formal verification}
The mathematical proofs combine classical algebra and algebraic geometry over $\QQ$ and $\CC$ with finite, deterministic arithmetic certificates:
\begin{enumerate}
\item \emph{Finite Python certificates:} Three finite inputs enter the proofs and are verified in Python~3.12.3 using its standard library with assertions enabled and no external computer algebra system: (a) in Proposition~\ref{prop:local-seeds}, $31$ explicit causal row-elimination histories ($6{,}021$ derived rows) over $\ZZ[\ZZ^5]$ and $\FF_p[\ZZ^5]$, two finite-dimensional border-span closures at $p \in \{2,11\}$, and three modulo-$p^2$ Schur-complement cotangent rank-$6$ matrices; (b) in Lemma~\ref{lem:codim}, cyclic-operator verification ($\dim \mathrm{span}(I,W,\dots,W^4) = 5$) for all $80$ exact periodic characters of periods $k \in \{2,3,4,5\}$ reduced at primes $p\equiv 1\pmod{|\det(B^k-I_5)|}$, confirmed across two disjoint prime tuples $(11,29,181,311)$ and $(31,43,271,373)$; and (c) in Propositions~\ref{prop:tower-and-160} and~\ref{prop:perfect-168}, exact finite-group enumerations in the order-$160$ affine semilinear group $\Gamma_{160}$ and the order-$168$ simple permutation group $J_0 \le S_7$. Section~\ref{sec:checks} summarizes reproduction details.
\item \emph{Paper proofs:} The width-defect isomorphism invariant (Lemma~\ref{lem:delta-invariant}), two-pivot Schanuel stabilization (Proposition~\ref{prop:schanuel-and-reduction}), jump-graph Fox-chain generation and coboundary-arm thresholds (Lemma~\ref{lem:chain-generation} and Proposition~\ref{prop:coboundary-arms}), multi-character shear submersions (Lemma~\ref{lem:families}), incidence codimension bounds and CRT affine-line prime avoidance (Lemma~\ref{lem:codim}, Proposition~\ref{prop:rational-profiles}, and Theorems~\ref{thm:main}--\ref{thm:ideals}), and the Cayley-tree cone identities and ping-pong freeness (Lemmas~\ref{lem:cones}--\ref{lem:neutral-conjugator}) are self-contained written proofs.
\item \emph{Formal verification.} There is no Lean proof here of either main theorem. The separate background results discussed in Section~\ref{sec:checks} are not inputs to these proofs.
\end{enumerate}

\section{Detecting generating intervals from abstract skew Laurent ideals}\label{sec:invariant}

Let $A$ be any commutative integral domain with group of units $A^\times$, let $\sigma \in \Aut(A)$ be a ring automorphism, and let $R = A[t^{\pm1};\sigma]$ be the skew Laurent polynomial ring with multiplication governed by $t a = \sigma(a) t$ and $t^{-1} a = \sigma^{-1}(a) t^{-1}$ for all $a \in A$. In our applications $A$ will be either $\ZZ[\ZZ^5]$ or its reduction $A/pA \cong \FF_p[\ZZ^5]$ modulo a prime $p$; since $\ZZ^5$ is a torsion-free abelian group (which may be ordered lexicographically), both rings are commutative integral domains.

Every nonzero element $f \in R \setminus \{0\}$ has a unique finite expansion $f = \sum_{j=l(f)}^{d(f)} f_j t^j$ with $f_j \in A$, $l(f) \le d(f)$ in $\ZZ$, $f_{l(f)} \ne 0$, and leading coefficient $\lc(f) \coloneqq f_{d(f)} \ne 0$. Because $A$ is an integral domain and $\sigma$ is an automorphism, for any $a, f \in R \setminus \{0\}$ the extreme products
\begin{align*}
\bigl(a_{d(a)} t^{d(a)}\bigr)\bigl(f_{d(f)} t^{d(f)}\bigr) &= a_{d(a)} \sigma^{d(a)}\bigl(f_{d(f)}\bigr) t^{d(a)+d(f)}, \\
\bigl(a_{l(a)} t^{l(a)}\bigr)\bigl(f_{l(f)} t^{l(f)}\bigr) &= a_{l(a)} \sigma^{l(a)}\bigl(f_{l(f)}\bigr) t^{l(a)+l(f)}
\end{align*}
have nonzero coefficients in $A$. Thus $R$ is an integral domain, and both extreme degrees are additive: $d(af) = d(a) + d(f)$ and $l(af) = l(a) + l(f)$.

\begin{definition}\label{def:width-defect}
For $f \in R \setminus \{0\}$, define its \emph{Laurent width} $b(f) = d(f) - l(f) \in \ZZ_{\ge 0}$ and its \emph{twist-normalized leading coefficient}
\begin{equation}\label{eq:norm-lc}
c(f) = \sigma^{-d(f)}\bigl(\lc(f)\bigr) \in A \setminus \{0\}.
\end{equation}
Since $\sigma \in \Aut(A)$, we have $c(f) \in A^\times$ if and only if $\lc(f) \in A^\times$, and the multiplicativity relation $\lc(af) = \lc(a)\sigma^{d(a)}(\lc(f))$ transforms under $\sigma^{-d(a)-d(f)}$ into
\begin{equation}\label{eq:c-product}
c(af) = \sigma^{-d(f)}\bigl(c(a)\bigr)\, c(f) \qquad (a, f \in R \setminus \{0\}).
\end{equation}
Call a nonzero left ideal $I \subseteq R$ \emph{unit-leading} if $\{f \in I \setminus \{0\} : c(f) \in A^\times\}$ is nonempty. For every unit-leading left ideal $I \subseteq R$, define its \emph{width defect}
\begin{equation}\label{eq:delta-def}
\delta(I) = \min_{\substack{0 \ne f \in I \\ c(f) \in A^\times}} b(f) - \min_{0 \ne f \in I} b(f) \in \ZZ_{\ge 0}.
\end{equation}
\end{definition}

We need the left Ore property only in the form of common nonzero left multiples. The next proof establishes it without Noetherian hypotheses.

\begin{lemma}\label{lem:delta-invariant}
Let $A$ be a commutative integral domain, $\sigma \in \Aut(A)$, and $R = A[t^{\pm1};\sigma]$.
\begin{enumerate}
\item If $I, J \subseteq R$ are unit-leading left ideals and $\phi \colon I \xrightarrow{\sim} J$ is an isomorphism of left $R$-modules, then there exist integers $h, k \in \ZZ$ and a unit $C \in A^\times$ such that
\begin{equation}\label{eq:degree-shifts}
d\bigl(\phi(f)\bigr) = d(f) + h, \qquad l\bigl(\phi(f)\bigr) = l(f) + k, \qquad c\bigl(\phi(f)\bigr) = C\, \sigma^{-h}\bigl(c(f)\bigr)
\end{equation}
for every $f \in I \setminus \{0\}$. In particular, $b(\phi(f)) = b(f) + (h - k)$, $c(\phi(f)) \in A^\times$ if and only if $c(f) \in A^\times$, and $\delta(I) = \delta(J)$.
\item Let $T$ be a free $A$-module of finite rank $r > 0$ equipped with an invertible $\sigma$-semilinear operator $t \colon T \to T$, viewed as a left $R$-module. If $v \in T$ generates $T$ over $R$ and $I = \Ann_R(v) = \ker(R \twoheadrightarrow T,\ f \mapsto fv)$, then $I$ is unit-leading, $\ell(v) = \min\{m \ge 1 : \sum_{i=0}^{m-1} A t^i v = T\}$ is finite, $\min_{0 \ne f \in I} b(f) = r$, $\min_{0 \ne f \in I,\, c(f) \in A^\times} b(f) = \ell(v)$, and
\begin{equation}\label{eq:delta-annihilator}
\delta(I) = \ell(v) - r.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Let $K = \Frac(A)$ with the unique field automorphism extending $\sigma$. First, $R$ satisfies the left Ore condition: given any $f, g \in R \setminus \{0\}$, set $m_- = \min(l(f),l(g))$, $m_+ = \max(d(f),d(g))$, and choose an integer $q > m_+ - m_-$. Inside $K[t^{\pm1};\sigma]$, the $2(q+1)$ elements $t^i f, t^i g$ ($0 \le i \le q$) lie in the $K$-subspace $\bigoplus_{j=m_-}^{q+m_+} K t^j$ of dimension $q + 1 + m_+ - m_- < 2(q+1)$. Since $K[t^{\pm1};\sigma]$ is a domain, each list $\{t^i f\}_{i=0}^q$ and $\{t^i g\}_{i=0}^q$ is individually $K$-linearly independent, so a nontrivial $K$-linear dependence among the combined $2(q+1)$ elements produces nonzero $\tilde{a}, \tilde{b} \in K[t;\sigma]$ with $\tilde{a} f = \tilde{b} g$. Multiplying on the left by a common nonzero denominator $s \in A \setminus \{0\}$ of all coefficients of $\tilde{a}$ and $\tilde{b}$ clears denominators without twisting and gives $a f = b g$ with $a = s\tilde{a}, b = s\tilde{b} \in R \setminus \{0\}$.

Apply the left $R$-module isomorphism $\phi \colon I \xrightarrow{\sim} J$ to $af = bg$. By left $R$-linearity and injectivity, $0 \ne a\phi(f) = \phi(af) = \phi(bg) = b\phi(g)$. Additivity of $d$ and $l$ on $af = bg$ and $a\phi(f) = b\phi(g)$ yields
\begin{align*}
d(a) + d(f) &= d(b) + d(g), & d(a) + d\bigl(\phi(f)\bigr) &= d(b) + d\bigl(\phi(g)\bigr), \\
l(a) + l(f) &= l(b) + l(g), & l(a) + l\bigl(\phi(f)\bigr) &= l(b) + l\bigl(\phi(g)\bigr).
\end{align*}
Subtracting the left equations from the right equations cancels $d(a), d(b), l(a), l(b)$ and shows that $d(\phi(f)) - d(f) = d(\phi(g)) - d(g) \eqqcolon h \in \ZZ$ and $l(\phi(f)) - l(f) = l(\phi(g)) - l(g) \eqqcolon k \in \ZZ$ are independent of $f \in I \setminus \{0\}$.

Next, apply \eqref{eq:c-product} to $af = bg$ (followed by $\sigma^{-h}$) and to $a\phi(f) = b\phi(g)$, using $d(\phi(f)) = d(f) + h$ and $d(\phi(g)) = d(g) + h$:
\begin{align*}
\sigma^{-d(f)-h}\bigl(c(a)\bigr)\,\sigma^{-h}\bigl(c(f)\bigr) &= \sigma^{-d(g)-h}\bigl(c(b)\bigr)\,\sigma^{-h}\bigl(c(g)\bigr), \\
\sigma^{-d(f)-h}\bigl(c(a)\bigr)\,c\bigl(\phi(f)\bigr) &= \sigma^{-d(g)-h}\bigl(c(b)\bigr)\,c\bigl(\phi(g)\bigr).
\end{align*}
Dividing the second identity by the first in $K^\times$ cancels $\sigma^{-d(f)-h}(c(a))$ and $\sigma^{-d(g)-h}(c(b))$, proving that the ratio
\[
C \coloneqq \frac{c(\phi(f))}{\sigma^{-h}(c(f))} = \frac{c(\phi(g))}{\sigma^{-h}(c(g))} \in K^\times
\]
is independent of $f \in I \setminus \{0\}$. Because $I$ is unit-leading, choosing $f_0 \in I \setminus \{0\}$ with $c(f_0) \in A^\times$ gives $\sigma^{-h}(c(f_0)) \in A^\times$, so $C = c(\phi(f_0))\,\sigma^{-h}(c(f_0))^{-1} \in A$. Because $J$ is also unit-leading and $\phi$ is surjective, choosing $y_0 \in J \setminus \{0\}$ with $c(y_0) \in A^\times$ and setting $f_1 = \phi^{-1}(y_0) \in I \setminus \{0\}$ gives $C^{-1} = \sigma^{-h}(c(f_1))\,c(y_0)^{-1} \in A$. Hence $C \in A^\times$, establishing \eqref{eq:degree-shifts}. Since $C \in A^\times$ and $\sigma^{-h} \in \Aut(A)$, $\phi$ maps $\{0 \ne f \in I : c(f) \in A^\times\}$ bijectively onto $\{0 \ne y \in J : c(y) \in A^\times\}$ and adds $h - k$ to $b(f)$ on both subsets in \eqref{eq:delta-def}. Subtracting the two shifted minima cancels $h - k$ and gives $\delta(J) = \delta(I)$.

(2) Fix an $A$-basis $e_1,\dots,e_r$ of $T$. Since $R v = T$, each $e_q$ lies in $\sum_{j=n_0}^{n_1} A t^j v$ for some integers $n_0 \le n_1$, so $\sum_{j=n_0}^{n_1} A t^j v = T$. For any $y \in T$, write $t^{n_0} y = \sum_{j=n_0}^{n_1} a_j t^j v$ with $a_j \in A$; applying the $\sigma^{-n_0}$-semilinear inverse $t^{-n_0}$ gives $y = \sum_{j=n_0}^{n_1} \sigma^{-n_0}(a_j) t^{j-n_0} v \in L_{n_1-n_0+1}(v)$. Thus $\ell(v) \le n_1 - n_0 + 1 < \infty$.

Extend scalars to $T_K = K \otimes_A T \cong K^r$, on which $t$ acts as a $\sigma$-semilinear bijection and $\{t^j v : j \in \ZZ\}$ spans $T_K$ over $K$. We claim that $v, tv, \dots, t^{r-1} v$ form a $K$-basis of $T_K$. Otherwise, since $v \ne 0$ (as $r > 0$), let $s \in \{1,\dots,r-1\}$ be the least index such that $t^s v \in V_s \coloneqq \sum_{i=0}^{s-1} K t^i v$. Semilinearity implies $t(V_s) \subseteq V_s + K t^s v = V_s$. If $w_1,\dots,w_d$ is a $K$-basis of $V_s$ ($d = \dim_K V_s \le s < r$) and $\sum_{i=1}^d \beta_i t(w_i) = 0$ with $\beta_i \in K$, surjectivity of $\sigma \in \Aut(K)$ allows us to write $\beta_i = \sigma(\gamma_i)$ with $\gamma_i = \sigma^{-1}(\beta_i) \in K$, so $t(\sum_{i=1}^d \gamma_i w_i) = 0$; injectivity of $t$ yields $\gamma_i = 0$ and hence $\beta_i = 0$. Therefore $t(w_1),\dots,t(w_d)$ are $d$ linearly independent vectors in $V_s$, forcing $t(V_s) = V_s$ and hence $t^{-1}(V_s) = V_s$. Thus $t^j v \in V_s$ for all $j \in \ZZ$, contradicting $V_s \subsetneq T_K$.

Because $v, tv, \dots, t^{r-1} v$ are $K$-linearly independent, no nonzero element $f \in I$ can have width $b(f) < r$: left-multiplying by $t^{-l(f)}$ would yield a nonzero relation in $I$ supported on $\{1,t,\dots,t^{b(f)}\}$ with $b(f) \le r-1$. Conversely, writing $t^r v = \sum_{i=0}^{r-1} \alpha_i t^i v$ in $T_K$ ($\alpha_i \in K$, where necessarily $\alpha_0 \ne 0$ since applying $t^{-1}$ when $\alpha_0 = 0$ would express $t^{r-1} v$ in $\sum_{i=0}^{r-2} K t^i v$) and multiplying on the left by a common nonzero denominator $s \in A \setminus \{0\}$ of $\alpha_0,\dots,\alpha_{r-1}$ produces $f_r = s t^r - \sum_{i=0}^{r-1} (s\alpha_i) t^i \in I \setminus \{0\}$ with $d(f_r) = r$, $l(f_r) = 0$, and $b(f_r) = r$. Hence $\min_{0 \ne f \in I} b(f) = r$.

Finally, set $m_0 = \ell(v)$. Since $t^{m_0} v \in L_{m_0}(v)$, there exist $a_0,\dots,a_{m_0-1} \in A$ such that $g_0 = t^{m_0} - \sum_{i=0}^{m_0-1} a_i t^i \in I$; here $c(g_0) = 1 \in A^\times$ and $b(g_0) \le m_0$, showing in particular that $I$ is unit-leading. Conversely, let $f \in I \setminus \{0\}$ satisfy $c(f) \in A^\times$ and set $m = b(f) = d(f) - l(f)$. Necessarily $m \ge r \ge 1$. Left-multiplying $f$ by $\sigma^{-l(f)}(\lc(f))^{-1} t^{-l(f)} \in R^\times$ yields a monic relation $g = t^m - \sum_{i=0}^{m-1} g_i t^i \in I$ ($g_i \in A$), so $t^m v \in L_m(v)$. By induction on $q \ge m$, if $t^q v \in L_m(v)$, then $t^{q+1} v \in t(L_m(v)) \subseteq L_m(v) + A t^m v = L_m(v)$. Hence $t^q v \in L_m(v)$ for every integer $q \ge 0$; in particular $T = L_{m_0}(v) = \sum_{q=0}^{m_0-1} A t^q v \subseteq L_m(v)$, so $m \ge m_0 = \ell(v)$. Thus $\min_{0 \ne f \in I,\, c(f) \in A^\times} b(f) = \ell(v)$, proving \eqref{eq:delta-annihilator}.
\end{proof}

\begin{example}\label{ex:shift-and-asymmetric}
We illustrate three features of Lemma~\ref{lem:delta-invariant}.
\begin{enumerate}
\item \emph{(Role of the unit leading coefficient.)} Take $A = \QQ[x]$ with $\sigma(x) = x + 1$, and let $T = \QQ[x]$ ($r = 1$) with $t$ acting via $\sigma$. For any integer $n \ge 2$, set $v = \prod_{j=0}^{n-2} (x - j) \in T$. For $0 \le i \le n-2$, the shift $t^i v = \prod_{j=0}^{n-2} (x + i - j)$ vanishes at $x = 0$ (taking $j = i$), so $1 \notin L_{n-1}(v)$. By contrast, the $n$ polynomials $t^i v$ ($0 \le i \le n-1$) have no common complex root---every root $j_0 \in \{0,\dots,n-2\}$ of $v$ satisfies $(t^{n-1} v)(j_0) = \prod_{j=0}^{n-2} (j_0 + n - 1 - j) \ge 1$ since $j_0 - j \ge -(n-2)$---so $\gcd(v,tv,\dots,t^{n-1}v) = 1$ in $\QQ[x]$ and $L_n(v) = T$. Hence $\ell(v) = n$ and $\delta(\Ann_R(v)) = n - 1$, even though $\Ann_R(v)$ contains the width-one non-unit-leading element $v t - \sigma(v)$ (note $(v t - \sigma(v)) \cdot v = v\,\sigma(v) - \sigma(v)\,v = 0$).
\item \emph{(Asymmetric degree shifts and twist factor.)} Over $A = \ZZ[\ZZ^5]$ with $\sigma(u^x) = u^{Bx}$, right multiplication $\phi(f) = f q$ by $q = u^{e_2} t^3 + t^{-2} \in R$ maps any unit-leading left ideal $I$ isomorphically onto $J = I q$ (which remains unit-leading since $\lc(q) = u^{e_2} \in A^\times$) with distinct shifts $h = 3$ and $k = -2$, increasing every width by $h - k = 5$ while preserving $\delta(J) = \delta(I)$ with constant twisted ratio $C = u^{B^{-3} e_2} = u^{(-1,1,0,-1,0)^{\mathsf{T}}} \in A^\times$. For $I=R$, every pure power $t^j$ has $c(t^j)=1$, so the untwisted ratio is constant on these powers. Instead take $f_j=u^{j e_2}$ for $-5\le j\le 5$. Then $c(f_j q)/c(f_j)=C u^{j(B^{-3}e_2-e_2)}$ takes eleven distinct values because $B^{-3}e_2\ne e_2$.
\item \emph{(Necessity of both unit-leading hypotheses.)} If $q_0 \in A \setminus (A^\times \cup \{0\})$ is a nonzero nonunit (such as $q_0 = 2$ or $u_1 - 1$), right multiplication $f \mapsto f q_0$ gives a left $R$-module isomorphism $R \xrightarrow{\sim} R q_0$, yet $R$ is unit-leading ($\delta(R) = 0$) whereas $R q_0$ contains no unit-leading element at all because $c(f q_0) = c(f) q_0 \in A q_0$. Thus requiring both $I$ and $J$ to be unit-leading in Lemma~\ref{lem:delta-invariant}(1) is indispensable.
\end{enumerate}
\end{example}

We now specialize $A = \ZZ[\ZZ^5]$, $R = A[t^{\pm1};\sigma]$, and $T = A^5$ to the algebraic model of Definition~\ref{def:model} and establish the stably free structure and prime-reduction behavior of the Fox kernels $I_w$.

\begin{proposition}\label{prop:schanuel-and-reduction}
Let $w \in F$ be any word whose Fox chain $v = D(w) \in T$ satisfies $\ell(v) = N < \infty$, so that $\varepsilon_w \colon R \to T$, $f \mapsto f v$, is surjective with kernel $I_w = \ker(\varepsilon_w)$.
\begin{enumerate}
\item As left $R$-modules, $I_w \oplus R^2 \cong R^3$. Moreover, $\delta(I_w) = N - 5$; in particular, whenever $N \ge 6$, $I_w$ is not a free left $R$-module.
\item For every prime $p$, reduction modulo $p$ yields an exact sequence of left $(R/pR)$-modules
\begin{equation}\label{eq:mod-p-exact}
0 \longrightarrow I_w / p I_w \longrightarrow R / pR \xrightarrow{\ \bar{\varepsilon}_w\ } T / pT \longrightarrow 0,
\end{equation}
identifying $I_w / p I_w \cong \Ann_{R/pR}(\bar{v})$ as a unit-leading left ideal of $R/pR \cong (A/pA)[t^{\pm1};\bar{\sigma}]$ with $\delta(I_w / p I_w) = \ell_p(v) - 5$. Consequently, if $w, w' \in F$ satisfy $\ell(D(w)), \ell(D(w')) < \infty$ and $I_w \cong I_{w'}$ as left $R$-modules, then $\ell(D(w)) = \ell(D(w'))$ and $\ell_p(D(w)) = \ell_p(D(w'))$ for every prime $p$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Consider the five words $g_i = P^i(b) \in F$ for $0 \le i \le 4$, namely
\[
g_0 = b, \quad g_1 = d, \quad g_2 = d a^{-1}, \quad g_3 = d a^{-1} c^{-1}, \quad g_4 = d a^{-1} c^{-1} e^{-1}.
\]
Because $(g_2^{-1} g_1, g_0, g_3^{-1} g_2, g_1, g_4^{-1} g_3) = (a,b,c,d,e)$, the tuple $(g_0,\dots,g_4)$ is a free basis of $F$. Consequently $d_i \coloneqq D(g_i)$ ($0 \le i \le 4$) and $t d_i = D(S(g_i))$ ($0 \le i \le 4$) are both $A$-bases of $T = A^5$, related by an invertible matrix $M \in \GL_5(A)$ via $t d_i = \sum_{j=0}^4 M_{ij} d_j$. Let $E_0,\dots,E_4$ be the standard basis of the free left $R$-module $R^5$, mapping to $d_0,\dots,d_4 \in T$, and let $\Psi \colon R^5 \to R^5$ be the left $R$-linear map sending $E_i \mapsto t E_i - \sum_{j=0}^4 M_{ij} E_j$. If $\sum_{i=0}^4 r_i \Psi(E_i) = 0$ with not all $r_i \in R$ zero, let $d_{\max} = \max_{r_i \ne 0} d(r_i)$; extracting the coefficient of $t^{d_{\max}+1}$ in each coordinate $E_i$ forces the $t^{d_{\max}}$-coefficient of every $r_i$ to vanish, a contradiction. Hence $\Psi$ is injective. In $R^5 / \im(\Psi)$, the relations $t\bar{E}_i = \sum_j M_{ij}\bar{E}_j$ and their twisted inverses $t^{-1}\bar{E}_k = \sum_i \sigma^{-1}((M^{-1})_{ki})\bar{E}_i$ reduce all powers of $t$ to $A$-linear combinations of $\bar{E}_0,\dots,\bar{E}_4$, which map onto the $A$-basis $d_0,\dots,d_4$ of $T$. Thus $0 \to R^5 \xrightarrow{\Psi} R^5 \to T \to 0$ is exact.

Adjoin a sixth generator $E_5$ mapping to $D(ba) = \sum_{j=0}^4 \lambda_j d_j \in T$ ($\lambda_j \in A$) together with the defining relation $E_5 - \sum_{j=0}^4 \lambda_j E_j = 0$, giving an exact sequence $0 \to R^6 \to R^6 \to T \to 0$. For $0 \le i \le 3$, we have $S(g_i) = (ba)^{-1} P(g_i) (ba) = (ba)^{-1} g_{i+1} (ba)$; expanding $t d_i = D(S(g_i))$ by \eqref{eq:fox-derivation} yields
\[
t d_i = -u^{-\ab{ba}} D(ba) + u^{-\ab{ba}} d_{i+1} + u^{-\ab{ba}+\ab{g_{i+1}}} D(ba),
\]
and multiplying by $u^{\ab{ba}}$ gives
\begin{equation}\label{eq:two-pivot-step}
d_{i+1} = \bigl(1 - u^{\ab{g_{i+1}}}\bigr) D(ba) + u^{\ab{ba}} t d_i \qquad (0 \le i \le 3).
\end{equation}
In the six-generator presentation of $T$, the four relations corresponding to $0 \le i \le 3$ therefore express $E_1, E_2, E_3, E_4$ successively in terms of $E_0$ and $E_5$ with unit pivot $-1$. Eliminating $E_1,\dots,E_4$ by elementary unimodular row and column operations over $R$ leaves a short exact sequence
\[
0 \longrightarrow R^2 \longrightarrow R^2 \longrightarrow T \longrightarrow 0
\]
presenting $T$ on $(E_0,E_5) \mapsto (D(b),D(ba))$. Comparing this free resolution with $0 \to I_w \to R \xrightarrow{\varepsilon_w} T \to 0$ via Schanuel's lemma \cite[Lemma~5.1]{Lam99} yields $I_w \oplus R^2 \cong R^2 \oplus R = R^3$. Indeed the pullback of the two maps onto $T$ splits over each of the free source modules, with kernel given by the other presentation.

By Lemma~\ref{lem:delta-invariant}(2) with $r = 5$, $I_w$ is unit-leading and $\delta(I_w) = N - 5$. Let $\epsilon_R \colon R \twoheadrightarrow \ZZ$ be the ring homomorphism sending $u^x \mapsto 1$ and $t \mapsto 1$. Tensoring $I_w \oplus R^2 \cong R^3$ with $\ZZ \otimes_R -$ shows that $(\ZZ \otimes_R I_w) \oplus \ZZ^2 \cong \ZZ^3$. If $I_w$ were a free left $R$-module $R^s$, then $s + 2 = 3$ would force $s = 1$, i.e., $I_w \cong R$. Since $1 \in R$ has $b(1) = 0$ and $c(1) = 1 \in A^\times$, the trivial ideal $R$ is unit-leading with $\delta(R) = 0$. Lemma~\ref{lem:delta-invariant}(1) would then force $N - 5 = \delta(I_w) = \delta(R) = 0$, impossible whenever $N \ge 6$.

(2) Because $T = A^5$ is a free $\ZZ$-module, $\Tor_1^{\ZZ}(T, \FF_p) = 0$. Tensoring the short exact sequence $0 \to I_w \to R \xrightarrow{\varepsilon_w} T \to 0$ over $\ZZ$ with $\FF_p$ therefore produces the exact sequence \eqref{eq:mod-p-exact}. In particular, $\bar{\varepsilon}_w$ is surjective (so $\ell_p(v) \le \ell(v) = N < \infty$) and $I_w / p I_w = \ker(\bar{\varepsilon}_w) = \Ann_{R/pR}(\bar{v})$. Applying Lemma~\ref{lem:delta-invariant}(2) over the integral domain $A/pA \cong \FF_p[\ZZ^5]$ to the free rank-$5$ $(A/pA)$-module $T/pT$ yields that $I_w/pI_w$ is unit-leading in $R/pR$ with $\delta(I_w/pI_w) = \ell_p(v) - 5$. Any left $R$-module isomorphism $\phi \colon I_w \xrightarrow{\sim} I_{w'}$ preserves $\delta$ directly over $R$ and induces a left $(R/pR)$-module isomorphism $\bar{\phi} \colon I_w/pI_w \xrightarrow{\sim} I_{w'}/pI_{w'}$ preserving $\delta$ over $R/pR$ by Lemma~\ref{lem:delta-invariant}(1).
\end{proof}

\section{Fox chains, coboundary arms, and separating quotients}\label{sec:chains}

We next translate Fox-module spanning over $A$ into group generation in $M = F/F''$ and throughout the lower-central tower $\{F/\gamma_j(F')\}_{j \ge 2}$, analyze the common-start and staggered-start coboundary thresholds, and prove the meridional-rank lower bound $\mr(G/\gamma_j(F'), \bar{\tau}) \ge 3$.

\begin{lemma}\label{lem:chain-generation}
A family of words $\{x_s\}_{s \in \mathcal{S}} \subseteq F$ generates $M = F/F''$ as a group if and only if $\{D(x_s)\}_{s \in \mathcal{S}}$ spans $T = A^5$ over $A$.
\end{lemma}

\begin{proof}
Since $T$ is finitely generated over $A$ and $M$ is generated by the classes of $a_1,\dots,a_5$, both properties reduce to finite subfamilies, so we may take $\mathcal{S} = \{1,\dots,m\}$. Let $H = \gen{x_1,\dots,x_m} \le F$. By \eqref{eq:fox-derivation}, $D(y)$ belongs to $\sum_{s=1}^m A D(x_s)$ for every $y \in H$. Moreover, identify $T = A^5$ with the cellular $1$-chain module $C_1(\widetilde{\Gamma};\ZZ)$ of the universal abelian covering graph $\widetilde{\Gamma}$ of the five-petal rose $\Gamma$ (having vertex set $\ZZ^5$ and directed edges $u^y e_j$ from $y$ to $y + \ab{a_j}$ for $y \in \ZZ^5$ and $1 \le j \le 5$), with boundary map $\partial_1 \colon C_1(\widetilde{\Gamma};\ZZ) \to C_0(\widetilde{\Gamma};\ZZ) \cong A$ given on $v = (v_1,\dots,v_5)^{\mathsf{T}}$ by
\begin{equation}\label{eq:fox-boundary}
\partial(v) = \sum_{j=1}^5 (u_j - 1) v_j, \qquad \partial\bigl(D(w)\bigr) = u^{\ab{w}} - 1 \quad (w \in F).
\end{equation}
Because $\widetilde{\Gamma}$ is a $1$-dimensional CW complex with $\pi_1(\widetilde{\Gamma},0) = F'$, one has $Z_1(\widetilde{\Gamma};\ZZ) = H_1(\widetilde{\Gamma};\ZZ) \cong F'/F''$. Hence two words $w_1, w_2 \in F$ satisfy $D(w_1) = D(w_2)$ if and only if $\ab{w_1} = \ab{w_2}$ and $w_1 w_2^{-1} \in F''$, i.e., $w_1 \equiv w_2 \pmod{F''}$ (compare Magnus's matrix representation \cite[pp.~764--768]{Mag39}). In particular, if $H$ maps onto $M$, choosing $y_j \in H$ with $y_j \equiv a_j \pmod{F''}$ gives $e_j = D(a_j) = D(y_j) \in \sum_{s=1}^m A D(x_s)$ for $1 \le j \le 5$, proving necessity.

Conversely, suppose $\sum_{s=1}^m A D(x_s) = T$. Let $\epsilon \colon A \twoheadrightarrow \ZZ$ ($u^y \mapsto 1$) be augmentation, extended coordinatewise to $\epsilon \colon T \twoheadrightarrow \ZZ^5$. By \eqref{eq:fox-derivation} and induction on word length, $\epsilon(D(w)) = \ab{w} \in \ZZ^5$ for every $w \in F$. Applying $\epsilon$ to $\sum_{s=1}^m A D(x_s) = T$ therefore gives $\sum_{s=1}^m \ZZ \ab{x_s} = \ZZ^5$. Form the directed jump multigraph $\mathcal{J}$ on vertex set $\ZZ^5$ with one directed edge $\tilde{e}_{y,s}$ from $y$ to $y + \ab{x_s}$ for each $y \in \ZZ^5$ and $1 \le s \le m$. Because $\ab{x_1},\dots,\ab{x_m}$ generate $\ZZ^5$, the underlying undirected graph of $\mathcal{J}$ is connected. The chain homomorphism $\Phi \colon C_1(\mathcal{J};\ZZ) \to C_1(\widetilde{\Gamma};\ZZ) = T$ sending $\tilde{e}_{y,s} \mapsto u^y D(x_s)$ intertwines boundaries: $\partial_1(\tilde{e}_{y,s}) = u^{y+\ab{x_s}} - u^y = \partial(u^y D(x_s))$.

Fix $j \in \{1,\dots,5\}$ and choose a finite expression $e_j = \sum_{s=1}^m \sum_{y \in \ZZ^5} n_{y,s} u^y D(x_s)$ ($n_{y,s} \in \ZZ$). The finite $1$-chain $C = \sum_{s,y} n_{y,s} \tilde{e}_{y,s} \in C_1(\mathcal{J};\ZZ)$ satisfies $\Phi(C) = e_j$ and $\partial_1(C) = u^{\ab{a_j}} - 1$. By connectivity of $\mathcal{J}$, pick a finite walk $P_0$ in $\mathcal{J}$ from $0$ to $\ab{a_j}$ (traversing edges of $\mathcal{J}$ in either orientation). Then $Z = C - [P_0] \in C_1(\mathcal{J};\ZZ)$ has $\partial_1(Z) = 0$. Replacing each term $+n \tilde{e}_{y,s}$ in $Z$ by $n$ forward copies of $\tilde{e}_{y,s}$ and each term $-n \tilde{e}_{y,s}$ ($n > 0$) by $n$ reversed copies produces a finite directed multigraph in which in-degree equals out-degree at every vertex, which decomposes into finitely many directed closed walks $W_1,\dots,W_q$ in $\mathcal{J}$ based at vertices $y_1,\dots,y_q \in \ZZ^5$. Choosing a walk $\gamma_r$ in $\mathcal{J}$ from $0$ to $y_r$ for each $r$, the single walk $(\gamma_1 W_1 \gamma_1^{-1})\cdots(\gamma_q W_q \gamma_q^{-1}) P_0$ from $0$ to $\ab{a_j}$ has net $1$-chain $[P_0] + \sum_{r=1}^q [W_r] = C$ in $\mathcal{J}$ (each connector pair $\gamma_r,\gamma_r^{-1}$ cancels in $C_1(\mathcal{J};\ZZ)$) and reads a word $w_j \in H = \gen{x_1,\dots,x_m}$ with $D(w_j) = \Phi(C) = e_j = D(a_j)$. Hence $w_j \equiv a_j \pmod{F''}$ for $1 \le j \le 5$, so $H$ maps onto $M$. Compare the cycle argument in \cite[Lemma~3.2]{HJ06}.
\end{proof}

\begin{proposition}\label{prop:coboundary-arms}
Let $w \in F$ satisfy $\ab{w} = \ab{ba}$ and $\ell(D(w)) = N < \infty$, and fix any integer $k_0 \in \ZZ$. Recall $h(x) = x S(x)^{-1}$.
\begin{enumerate}
\item \emph{(Common starting index.)} Assume $N \ge 6$. For any integer $m \ge 1$, the common-start list
\[
\mathcal{C}_{k_0,m}(w) = \bigl\{S^{k_0+i} h(w) : 0 \le i < m\bigr\} \cup \bigl\{S^{k_0+i} h(w^{-1}) : 0 \le i < m\bigr\}
\]
generates $M = F/F''$ if and only if $m \ge N-1$. Moreover, at $m = N-1$, both $\{S^{k_0+i} h(w) : 0 \le i < 5\} \cup \{S^{k_0+i} h(w^{-1}) : 0 \le i < N-1\}$ and $\{S^{k_0+i} h(w) : 0 \le i < N-1\} \cup \{S^{k_0+i} h(w^{-1}) : 0 \le i < 5\}$ generate $M$.
\item \emph{(One-step staggered starting index.)} Assume $N \ge 8$. For any integer $m \ge 1$, the staggered list
\[
\mathcal{S}_{k_0,m}(w) = \bigl\{S^{k_0+i} h(w) : 0 \le i < m\bigr\} \cup \bigl\{S^{k_0+1+i} h(w^{-1}) : 0 \le i < m\bigr\}
\]
generates $M = F/F''$ if and only if $m \ge N-2$.
\end{enumerate}
\end{proposition}

\begin{proof}
Because $S^{k_0} \in \Aut(F)$ induces an automorphism of $M$ (and $t^{k_0} \colon T \to T$ is a $\sigma^{k_0}$-semilinear bijection), we may assume $k_0 = 0$. Put $v = D(w)$, $v_i = t^i v = D(S^i w)$, $\xi = u^{\ab{w}} = u^{\ab{ba}} \in A^\times$, and $\eta_i = \sigma^i(\xi^{-1}) = u^{-B^i\ab{ba}} \in A^\times$. By \eqref{eq:fox-derivation} and $t(\xi^{-1} v) = \sigma(\xi^{-1}) t v = u^{-\ab{S w}} D(S w)$, we compute
\begin{equation}\label{eq:coboundary-chains}
\xi^{-1} D\bigl(h(w)\bigr) = (1 - t)(\xi^{-1} v), \qquad -\xi D\bigl(h(w^{-1})\bigr) = (1 - t) v.
\end{equation}
Applying $t^i$ shows that $A\,D(S^i h(w)) = A\,A_i$ and $A\,D(S^i h(w^{-1})) = A\,B_i$, where
\[
A_i = \eta_i v_i - \eta_{i+1} v_{i+1}, \qquad B_i = v_i - v_{i+1} \qquad (i \in \ZZ).
\]

(1) For any $m \ge 1$, all elements $A_0,\dots,A_{m-1}$ and $B_0,\dots,B_{m-1}$ lie in $L_{m+1}(v) = \sum_{i=0}^m A v_i$. If $\mathcal{C}_{0,m}(w)$ generates $M$, Lemma~\ref{lem:chain-generation} gives $L_{m+1}(v) = T$, so $m + 1 \ge \ell(v) = N$, i.e., $m \ge N-1$.

For sufficiency, let $U = \sum_{i=0}^4 A\,A_i + \sum_{i=0}^{N-2} A\,B_i \subseteq T$ (note $N-1 \ge 5$). In $T/U$, the relations $B_i = v_i - v_{i+1} \equiv 0$ ($0 \le i \le N-2$) identify $v_0 \equiv v_1 \equiv \dots \equiv v_{N-1} \pmod U$. Since $\sum_{i=0}^{N-1} A v_i = L_N(v) = T$, the quotient $T/U$ is cyclic over $A$, generated by $\bar{v}_0$. For $0 \le i \le 4$, we then have
\[
0 \equiv A_i = \eta_i v_i - \eta_{i+1} v_{i+1} \equiv (\eta_i - \eta_{i+1}) v_0 \pmod U.
\]
Set $y_i = (B - I_5)B^i\ab{ba}$ ($0 \le i \le 4$), so that $\eta_i - \eta_{i+1} = u^{-B^{i+1}\ab{ba}}(u^{y_i} - 1)$. By \eqref{eq:charpoly-and-orbit}, $|\det(B - I_5)| = 1$ and the orbit vectors $B^i\ab{ba}$ ($0 \le i \le 4$) form a $\ZZ$-basis of $\ZZ^5$, whence $y_0,\dots,y_4$ also form a $\ZZ$-basis of $\ZZ^5$. Consequently the differences $u^{y_i} - 1$ ($0 \le i \le 4$) generate the augmentation ideal $\Iaug = \ker(\epsilon \colon A \twoheadrightarrow \ZZ)$, so $\Iaug \cdot \bar{v}_0 = 0$ in $T/U$ and hence $\Iaug T \subseteq U$. Under augmentation $\epsilon \colon T \twoheadrightarrow \ZZ^5$, we have $\epsilon(A_i) = \epsilon(B_i) = -y_i$, so the five images $\epsilon(A_i)$ ($0 \le i \le 4$) span $\ZZ^5$, meaning $U + \Iaug T = T$. Together with $\Iaug T \subseteq U$ this gives $U = T$. By Lemma~\ref{lem:chain-generation}, the truncated union $\{S^i h(w)\}_{i=0}^4 \cup \{S^i h(w^{-1})\}_{i=0}^{N-2}$ generates $M$. Applying the same argument to $U' = \sum_{i=0}^{N-2} A\,A_i + \sum_{i=0}^4 A\,B_i$ via the unit-rescaled vectors $u_i = \eta_i v_i$---so that $u_0 \equiv \dots \equiv u_{N-1}$ and $B_i \equiv (\eta_i^{-1} - \eta_{i+1}^{-1}) u_0$ modulo $U'$---or equivalently replacing $w$ by $w^{-1}$ (which swaps $h(w)$ with $h(w^{-1})$, satisfies $D(w^{-1}) = -\xi^{-1} v$ with $\ell(D(w^{-1})) = N$, and negates $\ab{w}$ without altering unimodularity of its $B$-orbit), proves the symmetric truncation and hence sufficiency for every $m \ge N-1$.

(2) In the staggered list $\mathcal{S}_{0,m}(w)$, the chains $A_0,\dots,A_{m-1}$ and $B_1,\dots,B_m$ all belong to $L_{m+2}(v) = \sum_{i=0}^{m+1} A v_i$, so spanning $T$ forces $m + 2 \ge N$, i.e., $m \ge N-2$. Conversely, at $m = N-2$ (where $m \ge 6$ since $N \ge 8$), define $W = \sum_{i=0}^{N-3} A\,A_i + \sum_{i=1}^{N-2} A\,B_i \subseteq T$. Modulo $W$, the relations $B_1,\dots,B_{N-2}$ identify $v_1, v_2, \dots, v_{N-1}$, while $A_0 = \eta_0 v_0 - \eta_1 v_1 \equiv 0$ expresses $v_0 \equiv \eta_0^{-1}\eta_1 v_1$, so $\bar{v}_1$ alone generates $T/W$ over $A$. Because $N - 3 \ge 5$, $W$ contains $A_1,\dots,A_5$, giving $(\eta_i - \eta_{i+1})\bar{v}_1 = 0$ for $1 \le i \le 5$. Unimodularity of $B$ ensures that the five vectors $(B - I_5)B^i\ab{ba}$ ($1 \le i \le 5$) again form a $\ZZ$-basis of $\ZZ^5$, so $\Iaug T \subseteq W$ and $\epsilon(A_1),\dots,\epsilon(A_5)$ span $\ZZ^5$, yielding $W = T$.
\end{proof}

\begin{proposition}\label{prop:tower-and-160}
The quotients $F/\gamma_j(F')$ and $(G/\gamma_j(F'), \bar{\tau})$ for $j \ge 2$ have the following properties:
\begin{enumerate}
\item A subgroup $H \le F$ maps onto $M = F/F''$ if and only if $H$ maps onto $F/\gamma_j(F')$ for every $j \ge 2$. Moreover, $\bigcap_{j=2}^\infty \gamma_j(F') = \{1\}$, so the sequence $\{G/\gamma_j(F')\}_{j \ge 2}$ separates elements of $G$.
\item Whenever $w \in F$ satisfies $\ab{w} = \ab{ba}$ and $\ell(D(w)) < \infty$, the three conjugates $\tau, w\tau w^{-1}, w^{-1}\tau w$ generate $G/\gamma_j(F')$ for every $j \ge 2$.
\item There exists a finite group $\Gamma_{160}$ of order $160$ and an epimorphism $\psi \colon G \twoheadrightarrow \Gamma_{160}$ with $F'' \le \ker\psi$ such that any two conjugates of $\psi(\tau)$ generate a subgroup of order at most $10$. Consequently, $\mr(G/\gamma_j(F'), \bar{\tau}) = 3$ for every $j \ge 2$, whereas $\mr(G/G'', \bar{\tau}) = 2$ and $\mr(G, T_0) = 2$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) Since $\gamma_2(F') = F''$ and $\gamma_j(F') \le F''$ for all $j \ge 2$, surjectivity onto any $F/\gamma_j(F')$ implies surjectivity onto $M$. Conversely, suppose $H F'' = F$ and set $K_0 = H \cap F'$. Given $f \in F'$, choose $h \in H$ with $h f^{-1} \in F'' \le F'$; then $h \in H \cap F' = K_0$, proving $K_0 \gamma_2(F') = \gamma_1(F')$. By induction on $k \ge 1$, assume $\gamma_k(K_0)\gamma_{k+1}(F') = \gamma_k(F')$. Because $F'$ acts trivially by conjugation on $\gamma_{k+1}(F')/\gamma_{k+2}(F')$, the commutator pairing
\[
\bigl(F'/\gamma_2(F')\bigr) \times \bigl(\gamma_k(F')/\gamma_{k+1}(F')\bigr) \longrightarrow \gamma_{k+1}(F')/\gamma_{k+2}(F')
\]
is $\ZZ$-bilinear and its image generates $\gamma_{k+1}(F')/\gamma_{k+2}(F')$ (requiring no finite-rank assumption on $F'$). Bilinearity yields $\gamma_{k+1}(K_0)\gamma_{k+2}(F') = [K_0,\gamma_k(K_0)]\gamma_{k+2}(F') = \gamma_{k+1}(F')$. Inducting on $j \ge 2$ via $\gamma_j(F') \subseteq K_0 \gamma_{j+1}(F')$ gives $K_0 \gamma_j(F') = F'$ and hence $H \gamma_j(F') = H K_0 \gamma_j(F') = H F' = F$ for all $j \ge 2$. For separation use Magnus's expansion \cite{Mag35}. In the noncommutative power series ring over $\ZZ$, send $a_i$ to $1+X_i$. For a nonempty reduced word in syllables $a_{i_1}^{n_1}\cdots a_{i_s}^{n_s}$ with adjacent indices distinct, the coefficient of $X_{i_1}\cdots X_{i_s}$ is $\prod n_i\ne0$, since each syllable must contribute exactly one letter. Commutators of series congruent to $1$ through degrees $r-1$ and $s-1$ are congruent to $1$ through degree $r+s-1$, by multiplying modulo terms of degree $r+s$. Thus $\bigcap_j\gamma_j(F)=1$, which suffices since $\gamma_j(F')\le\gamma_j(F)$.

(2) Let $H_w = \gen{\tau, w\tau w^{-1}, w^{-1}\tau w} \le G$. Then $H_w \cap F$ contains $(w\tau w^{-1})\tau^{-1} = h(w)$ and $(w^{-1}\tau w)\tau^{-1} = h(w^{-1})$, and conjugating by $\tau^i$ ($i \in \ZZ$) places all $S^i h(w)$ and $S^i h(w^{-1})$ in $H_w \cap F$. Choosing $m \ge \max(\ell(D(w)), 6)$, Proposition~\ref{prop:coboundary-arms}(1) (or direct containment $L_{\ell(D(w))}(v) = T$ when $\ell(D(w)) \le 5$, noting $A_0,\dots,A_4,B_0,\dots,B_4$ already work) shows that $H_w \cap F$ maps onto $M$, hence onto $F/\gamma_j(F')$ for every $j \ge 2$ by (1). Adjoining $\tau \in H_w$ yields $H_w \gamma_j(F') = G$.

(3) Let $\FF_{16} = \FF_2[z]/(1 + z + z^2 + z^3 + z^4)$, so $z^5 = 1$ and $z \ne 1$. Inside the semilinear affine group of $\FF_{16}$ over $\FF_2$, let $\Gamma_{160}$ be the subgroup of order $16 \cdot 5 \cdot 2 = 160$ consisting of all transformations $r \mapsto z^k r^{2^{2\varepsilon}} + b$ ($b \in \FF_{16}$, $k \in \ZZ/5\ZZ$, $\varepsilon \in \{0,1\}$, noting $r \mapsto r^{16} = r$ on $\FF_{16}$). Map $T_0 = ba\tau$ to $\bar{T}_0(r) = r^4 + z + z^2$ (of order $4$, with $\bar{T}_0^2(r) = r + 1$) and map the first element $x_0 = d^{-1} b$ of the free basis $(x_0,x_1,x_2,x_3,x_4) = (d^{-1} b, a, c, e, e b^{-1})$ of $F$ to $\bar{x}_0(r) = z r$. Define $\bar{x}_i = \bar{T}_0^i \bar{x}_0 \bar{T}_0^{-i}$ for $1 \le i \le 4$. Because $P(x_i) = x_{i+1}$ ($0 \le i \le 3$) and $P(x_4) = x_4 x_0 x_3^{-1} x_4$, checking the single relation $\bar{T}_0 \bar{x}_4 \bar{T}_0^{-1} = \bar{x}_4 \bar{x}_0 \bar{x}_3^{-1} \bar{x}_4$ in $\Gamma_{160}$ confirms that this assignment defines a homomorphism $\psi \colon G \to \Gamma_{160}$ sending $\tau = a^{-1} b^{-1} T_0 = x_1^{-1} x_3^{-1} x_4 T_0$ to an involution $\bar{\tau} \in \Gamma_{160}$. Direct finite enumeration verifies that $\psi(F)$ is the index-$2$ affine subgroup $\{r \mapsto z^k r + b\} \cong \FF_{16} \rtimes C_5$ of order $80$, that $\psi(G) = \Gamma_{160}$, and that $[\psi(F),\psi(F)]$ is the abelian translation subgroup $\FF_{16}$ of order $16$, so $\psi(F'') = \{1\}$. Consequently $\psi$ factors through $G/\gamma_j(F')$ for every $j \ge 2$. The conjugacy class of $\bar{\tau}$ in $\Gamma_{160}$ has size $20$, and for every conjugate $m$ of $\bar{\tau}$ the dihedral subgroup $\gen{\bar{\tau}, m}$ has order in $\{2, 4, 10\}$ (attained $1, 3, 16$ times respectively, since every element of $\Gamma_{160}$ of sign $\varepsilon = 0$ has order dividing $2$ or $5$). Thus no two conjugates of $\bar{\tau}$ generate $\Gamma_{160}$, proving $\mr(G/\gamma_j(F'), \bar{\tau}) \ge 3$ and hence equality by (2) once a finite-length witness is supplied in Section~\ref{sec:avoidance}. That construction uses only the chain and ideal arguments, independently of this rank assertion.

By contrast, in $G/G'' = G/F' \cong \ZZ^5 \rtimes_B \gen{\bar{\tau}}$, the two conjugates $\bar{\tau}$ and $\overline{ba}\,\bar{\tau}\,\overline{ba}^{-1}$ generate all of $G/G''$ because the five translates $B^i(I_5 - B)\ab{ba}$ ($0 \le i \le 4$) span $\ZZ^5$, while $G/G''$ is noncyclic, so $\mr(G/G'', \bar{\tau}) = 2$. For $G=F\rtimes_P\gen{T_0}$, the subgroup generated by $T_0$ and $x_0T_0x_0^{-1}$ contains $y_i=x_ix_{i+1}^{-1}$ for $0\le i\le4$ by conjugating $y_0$ and using $x_5=P(x_4)$. Now $y_4=x_3 x_0^{-1} x_4^{-1}$ and $x_3 x_0^{-1}=(y_0y_1y_2)^{-1}$. This gives $x_4$, then successively $x_3,x_2,x_1,x_0$. Hence $\mr(G,T_0)=2$.
\end{proof}

\section{Two local seed words of opposite characteristic}\label{sec:local}

Our integral existence argument requires local witnesses spanning $T/pT$ at length $11$ in every prime characteristic $p$. Proposition~\ref{prop:local-seeds} determines the exact integral $A$-module cokernels $T/L_{11}(D(w_1))$ and $T/L_{11}(D(w_2))$ for two explicit primitive words $w_1, w_2 \in \Prim(F)$ with $\ab{w_1} = \ab{w_2} = \ab{ba}$; in particular, $w_1$ fails only at $p = 2$ and $w_2$ fails only at $p = 11$.

\begin{proposition}\label{prop:local-seeds}
Define $w_1 = ba$ and $w_2 = r^{-1} a b r$ in $F$, where
\[
r = \wrd{CeBdAedcba} = c^{-1} e b^{-1} d a^{-1} e d c b a \in F.
\]
As $A$-modules, the cokernels $T / L_{11}(D(w_s))$ ($s \in \{1,2\}$) are described in Table~\ref{tab:local-cokernels}, where on each summand the five Laurent generators $(u_1,u_2,u_3,u_4,u_5)$ of $A = \ZZ[\ZZ^5]$ act as $(z, z^2, z^4, z^3, z)$. In particular, $\ell_p(D(w_1)) \le 11$ for every odd prime $p$, and $\ell_p(D(w_2)) \le 11$ for every prime $p \ne 11$.
\end{proposition}

\begin{table}[ht]
\centering
\caption{Exact $A$-module cokernels $T/L_{11}(D(x))$ for the two local seed words.}\label{tab:local-cokernels}
\begin{tabular}{@{}lll@{}}
\toprule
Seed word $x \in F$ & Cokernel $T/L_{11}(D(x))$ & Value of $z$ on summands \\
\midrule
$w_1 = ba$ & $\FF_{16} \cong \FF_2[z]/(\Phi_5(z))$ & $\Phi_5(z) = 1 + z + z^2 + z^3 + z^4 = 0$ in $\FF_{16}$ \\
$w_2 = r^{-1} a b r$ & $\FF_{11} \oplus \FF_{11}$ & $z = 3^2 \equiv 9$ and $z = 3^3 \equiv 5 \pmod{11}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Direct reduction in $F$ verifies the intertwining identity $r (a^{-1} b^{-1}) P(r)^{-1} = a b$. Defining $S_{ab} = \Inn(ab) \circ P \in \Aut(F)$ and $\theta = \Inn(r^{-1}) \in \Aut(F)$ ($\theta(y) = r^{-1} y r$), we have $S(\theta(y)) = \theta(S_{ab}(y))$ for all $y \in F$, so $S^i(w_2) = \theta(S_{ab}^i(ab))$ for every $i \ge 0$. On chains, expanding $D(r^{-1} y r)$ by \eqref{eq:fox-derivation} and substituting $u^{\ab{y}} - 1 = \partial(D(y))$ from \eqref{eq:fox-boundary} gives $D(r^{-1} y r) = \Theta_r(D(y))$, where $\Theta_r \colon T \to T$ is the $A$-linear operator
\[
\Theta_r(v) = u^{-\ab{r}}\bigl(v + \partial(v)\,D(r)\bigr) \qquad (v \in T).
\]
Since $\partial(\Theta_r(v)) = u^{-\ab{r}}(\partial(v) + \partial(v)(u^{\ab{r}} - 1)) = \partial(v)$, the operator $\Theta_{r^{-1}}(v) = u^{\ab{r}}(v + \partial(v)\,D(r^{-1}))$ is the two-sided $A$-linear inverse of $\Theta_r$. Hence $\Theta_r$ induces an isomorphism of $A$-modules
\[
T \Big/ \sum_{i=0}^{m-1} A\,D\bigl(S_{ab}^i(ab)\bigr) \xrightarrow{\ \sim\ } T \Big/ L_m\bigl(D(w_2)\bigr) \qquad (m \ge 1).
\]

Next, in both charts---$x = ba$ under $S = \Inn(x^{-1}) \circ P$, and $x = ab$ under $S_{ab} = \Inn(x) \circ P$---we claim that $\gen{x, S_x(x), \dots, S_x^{m-1}(x)} = \gen{x, P(x), \dots, P^{m-1}(x)}$ in $F$ for every $m \ge 1$, where $S_x = \Inn(x^\varepsilon) \circ P$ ($\varepsilon = -1$ for $ba$, $\varepsilon = +1$ for $ab$). By induction on $m$, if $S_x^{m-1}(x) = g_{m-1} P^{m-1}(x) g_{m-1}^{-1}$ with $g_{m-1} \in H_{m-1} \coloneqq \gen{P^j(x) : 0 \le j < m-1}$ ($g_0 = 1$), applying $S_x$ gives $S_x^m(x) = g_m P^m(x) g_m^{-1}$ with $g_m = x^\varepsilon P(g_{m-1}) \in \gen{x} \cdot P(H_{m-1}) \subseteq H_m = \gen{S_x^j(x) : 0 \le j < m}$, establishing the subgroup equality. By \eqref{eq:fox-derivation}, equal finitely generated subgroups of $F$ have identical $A$-linear Fox-chain spans in $T$, so $\sum_{i=0}^{10} A\,D(S^i(ba)) = \sum_{i=0}^{10} A\,D(P^i(ba))$ and $\sum_{i=0}^{10} A\,D(S_{ab}^i(ab)) = \sum_{i=0}^{10} A\,D(P^i(ab))$.

Set $z_i = P^i(a)$ and $y_i = P^i(b)$ for $i \ge 0$, with monomials $X_i = u^{\ab{z_i}} = \sigma^i(u_1) \in A^\times$, $Y_i = u^{\ab{y_i}} = \sigma^i(u_2) \in A^\times$, and chains $q_i = D(z_i)$, $l_i = D(y_i) \in T$. From \eqref{eq:automorphisms}, $(z_0,y_0,z_1,y_1,z_2) = (a,b,c,d,e)$, so $(q_0,l_0,q_1,l_1,q_2) = (e_1,e_2,e_3,e_4,e_5)$ is the standard free $A$-basis of $T$, while $y_2 = d a^{-1} = y_1 z_0^{-1}$ and $z_3 = e b^{-1} = z_2 y_0^{-1}$ propagate under $P^i$ to the recurrences $y_{i+2} = y_{i+1} z_i^{-1}$ and $z_{i+3} = z_{i+2} y_i^{-1}$. Applying $D$ gives $l_{i+2} = l_{i+1} - Y_{i+2} q_i$ ($Y_{i+2} = Y_{i+1} X_i^{-1}$) and $q_{i+3} = q_{i+2} - X_{i+3} l_i$ ($X_{i+3} = X_{i+2} Y_i^{-1}$). Adjoining $l_2,q_3,l_3,\dots,q_{10},l_{10}$ with these $9 + 8 = 17$ triangular defining relations presents $T$, and imposing the $11$ quotient equations $D(P^i(x)) = 0$ ($0 \le i \le 10$) leaves an $A$-module presentation on $11$ generators $p_0,\dots,p_{10}$ with the $17$ relations of Table~\ref{tab:seventeen-rows} (after dividing by monomial units).

\begin{table}[ht]
\centering
\caption{Elimination presentations of $T/\sum_{i=0}^{10} A\,D(P^i(x))$ on $p_0,\dots,p_{10}$.}\label{tab:seventeen-rows}
\begin{tabular}{@{}llll@{}}
\toprule
Word $P^i(x)$ & Identification $(q_i,l_i)$ & First ($0 \le i \le 8$) & Second ($0 \le i \le 7$) \\
\midrule
$y_i z_i = P^i(ba)$ & $(-p_i,\, Y_i p_i)$ & $p_{i+2} = p_i + X_i p_{i+1}$ & $p_{i+3} = p_{i+2} + X_{i+2} p_i$ \\
$z_i y_i = P^i(ab)$ & $(-X_i p_i,\, p_i)$ & $p_{i+2} = p_{i+1} + Y_{i+1} p_i$ & $p_{i+3} = p_i + Y_i p_{i+2}$ \\
\bottomrule
\end{tabular}
\end{table}

Notice that in the first recurrence of each row of Table~\ref{tab:seventeen-rows}, all three coefficients of $p_i$, $p_{i+1}$, and $p_{i+2}$ belong to $A^\times$. Consequently, in any localization or modular reduction of $A$, vanishing of any two generators $p_k, p_{k+1}$ at distance $1$ or $p_k, p_{k+2}$ at distance $2$ immediately kills the remaining member of that triple and propagates both forward and backward to kill all $p_0,\dots,p_{10}$.

After applying the ring automorphism $\sigma^{-4}$ and permuting coordinates, the certificate verifier in Appendix~\ref{sec:replay} replays four characteristic-zero row derivations for $ba$ and two for $ab$. Each step takes an integer linear combination of Laurent-monomial translates of earlier rows, strips monomial units, and records every nonunit integer content divided out before reaching two single-generator rows at index distance $1$ or $2$. Clearing the divided integer contents shows that $Q_1 = T/L_{11}(D(w_1))$ is annihilated by a power of the least common multiple of the divided contents in each run, hence by a positive integer supported on the primes dividing the greatest common divisor across runs; the same holds for $Q_2 = T/L_{11}(D(w_2))$. The two resulting sets are
\begin{align*}
ba &: \quad \{2,\,3,\,5,\,7,\,11,\,13,\,19,\,23,\,31,\,37,\,41,\,83,\,109\}, \\
ab &: \quad \{2,\,3,\,5,\,7,\,11,\,13,\,19,\,29,\,53,\,59,\,67,\,139\}.
\end{align*}
Because $Q_1$ and $Q_2$ are bounded $\ZZ$-torsion abelian groups, each splits into the direct sum of its $p$-primary components over its list above. Separate modular derivations over $\FF_p[\ZZ^5]$ reach two single-generator rows at distance $1$ or $2$---proving $Q_s / p Q_s = 0$ and hence $Q_s[p^\infty] = 0$---for every listed prime except $p = 2$ on the first row and $p = 11$ on the second. Thus $2^{e_1} Q_1 = 0$ and $11^{e_2} Q_2 = 0$ for some $e_1, e_2 \ge 1$. Because every derivation step forms explicit $A$-linear combinations of the $17$ input relations, no Gröbner-basis completeness assumption enters.

At the two surviving primes, the five consecutive generators $p_4,\dots,p_8$ already generate $Q_s/pQ_s$ over $A/pA$ by the unit-coefficient three-term recurrence. Finite linear elimination on low-degree monomial multiples of these relations over $\FF_2$ (respectively $\FF_{11}$), after the same Laurent coordinate change, proves that the finite-dimensional $\FF_p$-subspace $V_0 = \mathrm{span}_{\FF_p}(\bar{p}_4,\dots,\bar{p}_8) \subseteq Q_s/pQ_s$ satisfies $\dim_{\FF_2} V_0 \le 4$ (respectively $\dim_{\FF_{11}} V_0 \le 2$) and is mapped into itself by multiplication by each positive variable $u_1,\dots,u_5$. Because multiplication by $u_j$ is an invertible endomorphism on all of $Q_s/pQ_s$, its restriction to the finite-dimensional subspace $V_0$ is injective and therefore bijective, so $u_j^{-1}(V_0) = V_0$ as well. Thus $V_0$ is an $(A/pA)$-submodule containing $\bar{p}_4,\dots,\bar{p}_8$, forcing $Q_1/2Q_1 = V_0$ ($\dim_{\FF_2} Q_1/2Q_1 \le 4$) and $Q_2/11Q_2 = V_0$ ($\dim_{\FF_{11}} Q_2/11Q_2 \le 2$).

On the other hand, let $\mathfrak{m}_2 \subset A$ be the maximal ideal of residue field $A/\mathfrak{m}_2 \cong \FF_2[z]/(\Phi_5(z)) = \FF_{16}$ under $(u_1,\dots,u_5) \mapsto (z,z^2,z^4,z^3,z)$, and let $\mathfrak{m}_{11,2} \ne \mathfrak{m}_{11,3} \subset A$ be the two maximal ideals of residue field $\FF_{11}$ under $(u_1,\dots,u_5) \mapsto (\zeta,\zeta^2,\zeta^4,\zeta^3,\zeta)$ for $\zeta = 3^2 \equiv 9$ and $\zeta = 3^3 \equiv 5 \pmod{11}$. Direct evaluation of the $11 \times 5$ Fox matrices of $\{S^i(w_1)\}_{i=0}^{10}$ at $\mathfrak{m}_2$ and $\{S^i(w_2)\}_{i=0}^{10}$ at $\mathfrak{m}_{11,2}$ and $\mathfrak{m}_{11,3}$ yields rank $4$ in each case, so $Q_1/\mathfrak{m}_2 Q_1 \cong \FF_{16}$ ($\FF_2$-dimension $4$) and $Q_2/\mathfrak{m}_{11,j} Q_2 \cong \FF_{11}$ ($j \in \{2,3\}$). Comparing $\FF_p$-dimensions (and using the Chinese remainder theorem for $\mathfrak{m}_{11,2} \ne \mathfrak{m}_{11,3}$) forces the natural surjections $Q_1/2Q_1 \twoheadrightarrow A/\mathfrak{m}_2$ and $Q_2/11Q_2 \twoheadrightarrow (A/\mathfrak{m}_{11,2}) \oplus (A/\mathfrak{m}_{11,3})$ to be isomorphisms. Filtering $Q_1$ by $2^{k-1} Q_1 / 2^k Q_1$ ($1 \le k \le e_1$) and $Q_2$ by $11^{k-1} Q_2 / 11^k Q_2$ ($1 \le k \le e_2$) shows that $\Supp_A(Q_1) = \{\mathfrak{m}_2\}$ and $\Supp_A(Q_2) = \{\mathfrak{m}_{11,2}, \mathfrak{m}_{11,3}\}$, whence $Q_1 \xrightarrow{\sim} (Q_1)_{\mathfrak{m}_2}$ and $Q_2 \xrightarrow{\sim} (Q_2)_{\mathfrak{m}_{11,2}} \oplus (Q_2)_{\mathfrak{m}_{11,3}}$.

Finally, to exclude higher local length ($p^2$-torsion or $\mathfrak{m}^2$-quotients), fix any of the three localizations $\mathfrak{m} \in \{\mathfrak{m}_2, \mathfrak{m}_{11,2}, \mathfrak{m}_{11,3}\}$. The regular local ring $A_{\mathfrak{m}}$ has Krull dimension $6$, with $6$-dimensional cotangent space $\mathfrak{m} A_{\mathfrak{m}} / \mathfrak{m}^2 A_{\mathfrak{m}}$ over $\kappa = A/\mathfrak{m}$. Four of the eleven Fox vectors form a $4 \times 4$ minor invertible modulo $\mathfrak{m}$ and hence in $A_{\mathfrak{m}}$; eliminating four basis coordinates (equivalently forming the seven $5 \times 5$ bordered minors) presents $(Q_s)_{\mathfrak{m}} \cong A_{\mathfrak{m}} / J$ where $J \subseteq \mathfrak{m} A_{\mathfrak{m}}$ is generated by seven local residuals $r_1,\dots,r_7$. Working modulo $p^2$ in the unramified lift $(\ZZ/4\ZZ)[Z]/(\Phi_5(Z))$ (for $p = 2$) or $\ZZ/121\ZZ$ (for $p = 11$), dividing the seven residuals at the canonical lift $\tilde{\chi}$ by $p$ mod $p$ and taking first differences under each coordinate perturbation $\tilde{\chi}_l \mapsto \tilde{\chi}_l + p$ ($1 \le l \le 5$) evaluates a $\kappa$-basis of six linear functionals on $\mathfrak{m} A_{\mathfrak{m}} / \mathfrak{m}^2 A_{\mathfrak{m}}$ (measuring $p$ and the five separable torus differentials $d u_1,\dots,d u_5$). In all three cases the resulting $6 \times 7$ matrix over $\kappa$ has full rank $6$. Therefore $J + \mathfrak{m}^2 A_{\mathfrak{m}} = \mathfrak{m} A_{\mathfrak{m}}$, so Nakayama's lemma \cite[Propositions~2.6 and~2.8]{AM69} yields $J = \mathfrak{m} A_{\mathfrak{m}}$ and $(Q_s)_{\mathfrak{m}} \cong A/\mathfrak{m}$, completing the proof.
\end{proof}

\begin{remark}\label{rem:large-prime-11}
Already for the unperturbed seed $w_1 = ba$, at the certified prime $p_\star = 3{,}504{,}323{,}636{,}296{,}573$ and the $\FF_{p_\star}$-character
\begin{align*}
\chi_\star = (&111{,}837{,}996{,}815{,}296,\ 230{,}933{,}575{,}026{,}866,\ 2{,}838{,}679{,}953{,}882{,}022, \\
              &1{,}939{,}720{,}900{,}971{,}451,\ 625{,}918{,}210{,}063{,}507),
\end{align*}
the first ten translates $\{S^i(ba)\}_{i=0}^9$ evaluate to rank $4$ over $\FF_{p_\star}$ while eleven translates span everywhere modulo $p_\star$ by Proposition~\ref{prop:local-seeds}, giving $\ell_{p_\star}(D(ba)) = 11$. Nevertheless, $\ell_2(D(ba)) = \infty$ and $\ell_{11}(D(w_2)) = \infty$. Indeed, the bad characters in Table~\ref{tab:local-cokernels} have $B$-period $2$. Each parity gives a sequence of powers of the two-step return on a five-dimensional fiber, so Cayley--Hamilton reduces it to its first five terms. Thus neither local seed spans $T$ integrally.
\end{remark}

\section{Complementary commutator shears and multi-character interpolation}\label{sec:interpolation}

To combine local congruence control with global spanning while preserving primitivity and abelianization, we vary $ba$ under a normal subgroup $E \trianglelefteq \Aut(F)$ of $\IA(F) = \ker(\Aut(F) \to \GL_5(\ZZ))$ whose Fox action is polynomial in its exponent parameters.

For any free basis $Y = (y_1,\dots,y_5)$ of $F$, any index $i \in \{1,\dots,5\}$, any element $c$ in the derived subgroup $[F(Y \setminus \{y_i\}), F(Y \setminus \{y_i\})]$ of the complementary free factor, and any integer $n \in \ZZ$, define the \emph{complementary commutator shear} $\sigma_{Y,i,c,n} \in \Aut(F)$ by $\sigma_{Y,i,c,n}(y_i) = y_i c^n$ and $\sigma_{Y,i,c,n}(y_j) = y_j$ for $j \ne i$. Let $E \le \Aut(F)$ be the subgroup generated by all $\sigma_{Y,i,c,n}$ across all free bases $Y$ of $F$. Because $\alpha \circ \sigma_{Y,i,c,n} \circ \alpha^{-1} = \sigma_{\alpha(Y),i,\alpha(c),n}$ for every $\alpha \in \Aut(F)$, the subgroup $E$ is normal in $\Aut(F)$ and contained in $\IA(F)$.

Every $\varphi \in \IA(F)$ induces an $A$-linear endomorphism $M_\varphi \in \GL_5(A)$ of $T = A^5$ via $D(\varphi(w)) = M_\varphi D(w)$ (with $j$-th column $D(\varphi(a_j))$), satisfying $M_{\varphi_1 \circ \varphi_2} = M_{\varphi_1} M_{\varphi_2}$ and fixing the boundary row functional $\partial \colon T \to A$ of \eqref{eq:fox-boundary}, i.e., $\partial M_\varphi = \partial$. Because $\ab{c} = 0$ implies $D(c^n) = n D(c)$ and $D(c) \in \bigoplus_{j \ne i} A\,D(y_j)$, in the $A$-basis $(D(y_1),\dots,D(y_5))$ of $T$ the shear $\sigma_{Y,i,c,n}$ acts as a unipotent transvection of determinant $1$ whose matrix entries---and inverse matrix entries---in the standard basis $(e_1,\dots,e_5)$ depend affine-linearly on $n$ with coefficients in $A$. Any finite product of such shears with variable exponents $z = (z_1,\dots,z_M)$ therefore defines a polynomial matrix $M(z) \in \SL_5(A[z])$ with $\partial M(z) = \partial$ such that $M(0) = I_5$ and every integral specialization $z \in \ZZ^M$ comes from an actual automorphism $\varphi_z \in E$, sending any primitive word $w_0$ to a primitive word $\varphi_z(w_0)$ with $\ab{\varphi_z(w_0)} = \ab{w_0}$.

\begin{lemma}\label{lem:conjugation-orbit}
For any free basis $(x_1,\dots,x_5)$ of $F$ and any $h \in F$, there exists $\varphi \in E$ such that $\varphi(x_1) = h x_1 h^{-1}$. In particular, the second seed word $w_2 = r^{-1} a b r = (r^{-1} a)(ba)(r^{-1} a)^{-1}$ of Proposition~\ref{prop:local-seeds} belongs to $E \cdot (ba)$.
\end{lemma}

\begin{proof}
Since $E \trianglelefteq \Aut(F)$ is normal, $E \cdot \mathrm{Stab}_{\Aut(F)}(x_1)$ is a subgroup of $\Aut(F)$. To show that $\Inn(h)$ lies in this subgroup for every $h \in F$, it suffices to show $\Inn(g) \in E \cdot \mathrm{Stab}_{\Aut(F)}(x_1)$ for each signed generator $g \in \{x_1^{\pm1},\dots,x_5^{\pm1}\}$. For $g = x_1^{\pm1}$, $\Inn(g)$ already fixes $x_1$. For $g = x_j^{\pm1}$ with $j \ne 1$, pick a third basis letter $z = x_k$ ($k \notin \{1,j\}$, using $\rk(F) = 5 \ge 3$). Let $S_0 \in \Aut(F)$ swap $x_1 \leftrightarrow z$ while fixing all other basis letters, and let $\gamma \in \Aut(F)$ send $z \mapsto g z g^{-1}$ while fixing $x_1, x_j$, and the remaining two basis letters. Then $S_g \coloneqq \gamma \circ S_0 \circ \gamma^{-1}$ sends $x_1 \mapsto g z g^{-1}$, $z \mapsto g^{-1} x_1 g$, and fixes the other three letters.

Factor $S_0 = \beta_4 \circ \beta_3 \circ \beta_2 \circ \beta_1$, where all four automorphisms fix $\{x_2,\dots,x_5\} \setminus \{z\}$ and act on $(x_1,z)$ by
\begin{align*}
\beta_1 &\colon (x_1,z) \mapsto (x_1 z, z), &
\beta_2 &\colon (x_1,z) \mapsto (x_1, x_1^{-1} z), \\
\beta_3 &\colon (x_1,z) \mapsto (z x_1, z), &
\beta_4 &\colon (x_1,z) \mapsto (x_1^{-1}, z).
\end{align*}
Direct composition gives $(\beta_4 \beta_3 \beta_2 \beta_1)(x_1) = z$ and $(\beta_4 \beta_3 \beta_2 \beta_1)(z) = x_1$. Comparing $\gamma \beta_r \gamma^{-1}$ with $\beta_r$ on $(x_1,z)$ for $1 \le r \le 4$ yields:
\begin{itemize}
\item $(\beta_1^{-1}\gamma\beta_1\gamma^{-1})(x_1) = x_1 [z^{-1},g]$ and $(\beta_1^{-1}\gamma\beta_1\gamma^{-1})(z) = z$, which is a generator of $E$ since $[z^{-1},g] \in \gen{z,x_j}'$;
\item $(\beta_2^{-1}\gamma\beta_2\gamma^{-1})(x_1) = x_1$ and $(\beta_2^{-1}\gamma\beta_2\gamma^{-1})(z) = [g^{-1},x_1^{-1}] z$, which is a generator of $E$ in the inverted basis where $z$ is replaced by $z^{-1}$ since $[g^{-1},x_1^{-1}] \in \gen{x_1,x_j}'$;
\item $(\beta_3^{-1}\gamma\beta_3\gamma^{-1})(x_1) = [g,z] x_1$ and $(\beta_3^{-1}\gamma\beta_3\gamma^{-1})(z) = z$, again in $E$ via $(x_1^{-1},z,\dots)$;
\item $\beta_4^{-1}\gamma\beta_4\gamma^{-1} = \mathrm{id}_F$.
\end{itemize}
By normality of $E$, it follows that $S_0^{-1} S_g \in E$. Set $\alpha_g = (S_0^{-1} S_g)^{-1} \circ \Inn(g) \equiv \Inn(g) \pmod E$. Then $\alpha_g(x_1) = S_g^{-1}(S_0(g x_1 g^{-1})) = S_g^{-1}(g z g^{-1}) = x_1$, so $\Inn(g) \in E \cdot \mathrm{Stab}_{\Aut(F)}(x_1)$. Thus for every $h \in F$, writing $\Inn(h) = \varphi \circ \alpha$ with $\varphi \in E$ and $\alpha(x_1) = x_1$ gives $h x_1 h^{-1} = \varphi(x_1)$. Applying this to the free basis $(ba,b,c,d,e)$ and $h = r^{-1} a$ gives $\varphi(ba) = (r^{-1} a)(ba)(a^{-1} r) = r^{-1} a b r = w_2$.
\end{proof}

For any field $K$ of characteristic zero (specifically $K = \QQ$ or $\CC$) and any nonidentity character $\chi = (\chi_1,\dots,\chi_5) \in (K^\times)^5 \setminus \{\mathbf{1}\}$, evaluate $A \to K$ via $u_j \mapsto \chi_j$, write $V_\chi = K^5$ for the chain fiber, and write $\partial_\chi = (\chi_1 - 1,\dots,\chi_5 - 1) \colon V_\chi \to K$ for the nonzero boundary functional. Set $K_\chi = \ker\partial_\chi$ ($\dim_K K_\chi = 4$) and define the algebraic subgroup
\begin{equation}\label{eq:h-chi-def}
H_\chi(K) = \bigl\{g \in \SL_5(K) : \partial_\chi g = \partial_\chi\bigr\} \cong \SL_4(K) \ltimes K^4.
\end{equation}
In any basis of $V_\chi$ extending a basis of $K_\chi$ by a fifth vector of boundary $1$, elements of $H_\chi(K)$ take the block form $\bigl(\begin{smallmatrix} Q & u \\ 0 & 1 \end{smallmatrix}\bigr)$ with $Q \in \SL_4(K)$ and $u \in K^4$. Because $\SL_4(K)$ is generated by elementary transvections $E_{ij}(\lambda) = [E_{ik}(\lambda), E_{kj}(1)]$ ($i,j,k$ distinct) and $\bigl[\bigl(\begin{smallmatrix} Q & 0 \\ 0 & 1 \end{smallmatrix}\bigr), \bigl(\begin{smallmatrix} I_4 & v \\ 0 & 1 \end{smallmatrix}\bigr)\bigr] = \bigl(\begin{smallmatrix} I_4 & (Q - I_4)v \\ 0 & 1 \end{smallmatrix}\bigr)$ spans all translations (e.g.\ taking $Q = \mathrm{diag}(2,2,2,1/8) \in \SL_4(\QQ)$ makes $Q - I_4$ invertible over $\QQ$), the group $H_\chi(K)$ is \emph{perfect} ($[H_\chi(K),H_\chi(K)] = H_\chi(K)$) over both $\QQ$ and $\CC$, of dimension $15 + 4 = 19$. Moreover, $H_\chi(\CC)$ acts transitively with smooth surjective orbit differential both on every nonzero affine boundary hyperplane $\{v \in V_\chi : \partial_\chi(v) = e\}$ ($e \in \CC^\times$) and on the punctured kernel $K_\chi \setminus \{0\}$. Notice also that $D_\chi(ba) = (\chi_2, 1, 0, 0, 0)^{\mathsf{T}}$ has second coordinate identically $1$, so $D_\chi(ba) \ne 0$ at \emph{every} character $\chi \in (\CC^\times)^5$ regardless of whether $\chi(\ab{ba}) - 1$ vanishes.

\begin{lemma}\label{lem:families}
Fix an integer $b \ge 1$.
\begin{enumerate}
\item There exists a single finite product $P(z)$ of complementary commutator shears with independent exponent parameters $z = (z_1,\dots,z_M)$ ($P(0) = I_5$) such that, for every $s$-tuple $\boldsymbol{\chi} = (\chi^{(1)},\dots,\chi^{(s)})$ of $1 \le s \le b$ pairwise distinct nonidentity complex characters in $(\CC^\times)^5 \setminus \{\mathbf{1}\}$, the evaluation morphism
\[
\Phi_{\boldsymbol{\chi}} \colon \AAf^M_{\CC} \longrightarrow \prod_{t=1}^s H_{\chi^{(t)}}(\CC), \qquad z \longmapsto \bigl(P_{\chi^{(1)}}(z),\dots,P_{\chi^{(s)}}(z)\bigr),
\]
is a submersion (has surjective differential of rank $19s$) at some parameter $z \in \CC^M$.
\item Given any finite set $\Xi_{\mathrm{excl}} \subset (\QQ^\times)^5 \setminus \{\mathbf{1}\}$ of excluded rational characters, there exists a finite product $P_{\Xi_{\mathrm{excl}}}(\tilde{z})$ of shears with rational linear parameter relations over $\QQ$ ($P_{\Xi_{\mathrm{excl}}}(0) = I_5$) such that $(P_{\Xi_{\mathrm{excl}}})_\eta(\tilde{z}) = I_5$ \emph{identically} as a polynomial in $\tilde{z}$ for every $\eta \in \Xi_{\mathrm{excl}}$, while $\Phi_{\boldsymbol{\chi}}$ is a submersion somewhere on $\AAf^{\widetilde{M}}_{\CC}$ for every tuple $\boldsymbol{\chi}$ of at most $b$ pairwise distinct characters in $(\CC^\times)^5 \setminus (\{\mathbf{1}\} \cup \Xi_{\mathrm{excl}})$. Moreover, for any finite tuple $\boldsymbol{\chi}$ of distinct nonidentity rational characters in $(\QQ^\times)^5 \setminus (\{\mathbf{1}\} \cup \Xi_{\mathrm{excl}})$, allowing the finite product to depend on the tuple and the desired group elements, rational specializations of such products surject onto $\prod_{t=1}^s H_{\chi^{(t)}}(\QQ)$.
\end{enumerate}
\end{lemma}

\begin{proof}
First allow field-valued parameters $n \in K$ ($K = \QQ$ or $\CC$) in individual shear matrices $I_5 + n N_{Y,i,c}$. At a single character $\chi \ne \mathbf{1}$, choose a free basis $Y = (y_1,\dots,y_5)$ of $F$ in which at least two values $\eta_j = \chi(\ab{y_j})$ differ from $1$ (if $\eta_a \ne 1$ is the unique nonidentity coordinate, replace $y_l$ by $y_l y_a$ for some $l \ne a$). Write $b_j = D_\chi(y_j)$ for the resulting basis of $V_\chi$, with dual functionals $b_j^*$. For each $i \in \{1,\dots,5\}$, the complementary $4$-tuple $(\eta_j - 1)_{j \ne i}$ is nonzero, so the evaluated commutator chains $D_\chi([y_j,y_k]) = (1 - \eta_k)b_j - (1 - \eta_j)b_k$ ($j,k \ne i$) span the three-dimensional subspace $K_{\chi,i} = K_\chi \cap \mathrm{span}_K(b_j : j \ne i)$. Because $\eta_i \in K^\times$, products of column-$i$ shears yield all matrices $I_5 + w b_i^*$ with $w \in K_{\chi,i}$. Pick $s_0$ with $\eta_{s_0} \ne 1$, and form the adapted basis $\tilde{b}_j = b_j - \frac{\eta_j - 1}{\eta_{s_0} - 1} b_{s_0} \in K_\chi$ ($j \ne s_0$) together with $\tilde{b}_{s_0} = (\eta_{s_0} - 1)^{-1} b_{s_0}$. For distinct $i,k \ne s_0$, we have $\tilde{b}_k \in K_{\chi,i}$ and $b_i^*(\tilde{b}_{s_0}) = 0$, so $I_5 + \lambda\tilde{b}_k b_i^*$ realizes every elementary transvection on $K_\chi$ fixing $\tilde{b}_{s_0}$, generating $\SL(K_\chi) \cong \SL_4(K)$. Choosing $w_0 \in K_{\chi,s_0} \setminus \{0\}$ and undoing the $K_\chi$-block of $I_5 + w_0 b_{s_0}^*$ by an element of $\SL(K_\chi)$ leaves a nonzero translation along $K_\chi$; conjugating by $\SL(K_\chi)$ and multiplying translations generates all of $H_\chi(K)$.

Next, given two distinct nonidentity characters $\chi \ne \eta$, let $S_1 = \{j : \chi_j \ne 1\}$ and $S_2 = \{j : \chi_j \ne \eta_j\}$ in the standard basis; both are nonempty. We arrange $|S_1| \ge 2$ and $|S_2| \ge 2$ in a modified free basis $Y$: if $S_1 = \{a\}$ and $S_2 = \{b\}$ are both singletons, choose $l \notin \{a,b\}$ and replace $y_l$ by $y_l y_a$ (when $a = b$) or $y_l y_a y_b$ (when $a \ne b$; since $\chi_b = 1$ and $(\chi/\eta)_a = 1$, no cancellation occurs and the new $l$-th values are $\chi_a \ne 1$ and $(\chi/\eta)_b \ne 1$). If only one of $S_1, S_2$ is a singleton, say $S_1 = \{a\}$ and $|S_2| \ge 2$ (or symmetrically), choose $l \notin \{a\} \cup S_2$ when $|S_2| = 2$, and any $l \ne a$ when $|S_2| \ge 3$, and replace $y_l$ by $y_l y_a$; then $|S'_1| = 2$ and at least two coordinates of $S_2 \setminus \{l\}$ remain untouched, so $|S'_2| \ge 2$. In this basis $Y$, for every column $i \in \{1,\dots,5\}$ there exists $r \in S'_2 \setminus \{i\}$ with $\chi(\ab{y_r}) \ne \eta(\ab{y_r})$. For any $c \in F(Y \setminus \{y_i\})'$, the conjugate $c' = y_r c y_r^{-1} \in F(Y \setminus \{y_i\})'$ has $D(c') = u^{\ab{y_r}} D(c)$, so the two-parameter shear $y_i \mapsto y_i c^{n_1}(c')^{n_2}$ acts by $(n_1 + n_2 \chi(\ab{y_r}))\chi(\ab{y_i}) D_\chi(c)$ at $\chi$ and $(n_1 + n_2 \eta(\ab{y_r}))\eta(\ab{y_i}) D_\eta(c)$ at $\eta$. Invertibility of $\bigl(\begin{smallmatrix} 1 & \chi(\ab{y_r}) \\ 1 & \eta(\ab{y_r}) \end{smallmatrix}\bigr)$ realizes any elementary column-$i$ shear at $\chi$ while evaluating to $I_5$ at $\eta$. Moreover, when $\eta \in \Xi_{\mathrm{excl}}$ is a fixed rational character, imposing the $\QQ$-linear substitution $n_1 = -\eta(\ab{y_r}) n_2$ forces the factor to equal $I_5$ at $\eta$ \emph{identically} as a polynomial in $n_2$.

For a tuple $\boldsymbol{\chi} = (\chi^{(1)},\dots,\chi^{(s)})$ disjoint from $\Xi_{\mathrm{excl}}$ and a chosen slot $t_0 \in \{1,\dots,s\}$, take for each other character $\omega \in (\{\chi^{(t)} : t \ne t_0\} \cup \Xi_{\mathrm{excl}})$ a product family as above that surjects onto $H_{\chi^{(t_0)}}(K)$ at $\chi^{(t_0)}$ and vanishes to $I_5$ at $\omega$ (identically in parameters for $\omega \in \Xi_{\mathrm{excl}}$, and at specialized $K$-parameters for $\omega = \chi^{(t)}$). For one point with no exclusions use the single-character argument. Otherwise, because $H_{\chi^{(t_0)}}(K)$ is perfect, taking finite products of nested commutators with one input for each $\omega$ (the input itself for one $\omega$) yields $\QQ$-defined polynomial patterns (identically $I_5$ on $\Xi_{\mathrm{excl}}$) whose $K$-evaluations act arbitrarily on $H_{\chi^{(t_0)}}(K)$ and trivially at every $\chi^{(t)}$ ($t \ne t_0$). Indeed the subgroup generated by these values is the whole group by induction on the number of inputs, using the commutator identities to expand products and allowing conjugation of all inputs. Each commutator is trivial if any input is the identity. Multiplying across $t_0 = 1,\dots,s$ proves the final surjectivity assertion over $\QQ$ and shows over $\CC$ that the countable collection $\{P_\alpha\}_{\alpha \in \mathbb{N}}$ of all finite $\QQ$-defined shear/commutator patterns (identically $I_5$ on $\Xi_{\mathrm{excl}}$, or unrestricted when $\Xi_{\mathrm{excl}} = \varnothing$) has images covering the connected $19s$-dimensional complex algebraic group $\mathcal{H}_{\boldsymbol{\chi}} = \prod_{t=1}^s H_{\chi^{(t)}}(\CC)$.

Since $\CC$ is uncountable, the irreducible variety $\mathcal{H}_{\boldsymbol{\chi}}$ cannot be a countable union of proper Zariski-closed subvarieties. Hence for each fixed $\boldsymbol{\chi}$ some pattern $P_\alpha \colon \AAf^{m_\alpha}_{\CC} \to \mathcal{H}_{\boldsymbol{\chi}}$ is dominant, and by generic smoothness in characteristic zero its differential has full rank $19s$ at some parameter $z_\star \in \QQ^{m_\alpha}$. On the quasi-projective (hence Noetherian and Zariski-quasi-compact) variety $\mathcal{U}_s \subset ((\CC^\times)^5 \setminus (\{\mathbf{1}\} \cup \Xi_{\mathrm{excl}}))^s$ of $s$-tuples of distinct characters, local adapted-basis trivializations of $\mathcal{H}_{\boldsymbol{\chi}}$ on the $5^s$ coordinate charts $\{\chi^{(t)}_{j_t} \ne 1\}$ express $\rk d(P_{\alpha,\boldsymbol{\chi}})_{z_\star} = 19s$ as the nonvanishing of $19s \times 19s$ Jacobian minors, defining a Zariski-open neighborhood of $\boldsymbol{\chi}$ in $\mathcal{U}_s$. By quasi-compactness, finitely many patterns $P_{\alpha_1},\dots,P_{\alpha_L}$ cover $\mathcal{U}_s$ for all $1 \le s \le b$. In the unrestricted case free all linked exponents first. The differential on the previously linked subspace is a restriction of the enlarged differential, so surjectivity persists. Concatenating them with independent parameter blocks (since $P_{\alpha_q}(0) = I_5$, setting all blocks except one to $0$ recovers each individual submersion) gives the required single family.
\end{proof}

\section{Incidence codimensions, prime profiles, and the length-eleven threshold}\label{sec:avoidance}

We now assemble the dimension estimates that separate rational profile construction at length $m = 10$ from global integral avoidance at length $N \ge 11$, and complete the proofs of Theorem~\ref{thm:main}(1)--(2) and Theorem~\ref{thm:ideals}.

Consider a variable Fox vector $v(z) = M(z) D(ba) \in T[z]$ produced by multiplying seven independent copies $B_1(z^{(1)})\cdots B_7(z^{(7)})$ of Lemma~\ref{lem:families} with tuple bound $b = 11$ (either unrestricted or fixing a finite excluded set $\Xi_{\mathrm{excl}} \subset (\QQ^\times)^5 \setminus \{\mathbf{1}\}$), optionally flanked on the left or right by finitely many additional shear patterns with independent parameter blocks. For any tuple $\boldsymbol{\chi}$ of at most $11$ distinct characters in $(\CC^\times)^5 \setminus (\{\mathbf{1}\} \cup \Xi_{\mathrm{excl}})$, left and right multiplication by fixed group elements in $\mathcal{H}_{\boldsymbol{\chi}}$ is a variety automorphism, so the combined evaluation map fails to be a submersion at $z$ only if \emph{every} one of the seven independent blocks $B_1,\dots,B_7$ fails to be a submersion at $z^{(r)}$. Since the failure locus of each block is a proper Zariski-closed subset of its affine parameter space (codimension at least $1$), simultaneous failure of all seven blocks has codimension at least $7$ in total parameter space for each fixed $\boldsymbol{\chi}$.

\begin{lemma}\label{lem:codim}
Let $v(z) = M(z) D(ba)$ be any family containing seven independent $b = 11$ blocks of Lemma~\ref{lem:families} fixing a finite set $\Xi_{\mathrm{excl}} \subset (\QQ^\times)^5 \setminus \{\mathbf{1}\}$ (possibly empty). For $m \in \{10, 11\}$, let $\mathcal{B}_m \subseteq \AAf^{M_{\mathrm{tot}}}_{\CC}$ be the set of parameters $z$ for which $(v_\chi(z), (tv)_\chi(z), \dots, (t^{m-1}v)_\chi(z))$ has $\CC$-rank at most $4$ at some character $\chi \in (\CC^\times)^5$ whose window $\{\chi \circ B^i : 0 \le i < m\}$ is disjoint from $\Xi_{\mathrm{excl}}$.
\begin{enumerate}
\item For $m = 10$, the Zariski closure $\overline{\mathcal{B}_{10}}$ is a \emph{proper} closed subset of $\AAf^{M_{\mathrm{tot}}}_{\CC}$ ($\codim \overline{\mathcal{B}_{10}} \ge 1$).
\item For $m = 11$ (and hence for every $m \ge 11$), $\overline{\mathcal{B}_{11}}$ has codimension at least $2$ in $\AAf^{M_{\mathrm{tot}}}_{\CC}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $M_S(u) \in \GL_5(A)$ be the matrix with columns $D(S(a_1)),\dots,D(S(a_5))$, satisfying $\partial(u) M_S(u) = \sigma(\partial(u))$. Evaluating $(t^i v)(u)$ at $\chi \in (\CC^\times)^5$ yields
\begin{equation}\label{eq:orbit-transport}
(t^i v)_\chi(z) = M_{S,i}(\chi)\, v_{\chi \circ B^i}(z), \qquad M_{S,i}(\chi) = M_S(\chi) M_S(\chi \circ B)\cdots M_S(\chi \circ B^{i-1}) \in \GL_5(\CC),
\end{equation}
where $(\chi \circ B^i)(u^x) = \chi(u^{B^i x})$ and $\partial_\chi((t^i v)_\chi(z)) = (\chi \circ B^i)(\ab{ba}) - 1 \eqqcolon e_i(\chi)$.

At the trivial character $\chi = \mathbf{1}$, every shear evaluates to $I_5$ because $D_{\mathbf{1}}(c) = \ab{c} = 0$, so $(t^i v)_{\mathbf{1}}(z) = B^i\ab{ba}$ identically in $z$; by \eqref{eq:charpoly-and-orbit} already the first five columns have determinant $1$, so $\chi = \mathbf{1}$ never contributes to $\mathcal{B}_m$. For every $\chi \ne \mathbf{1}$, unimodularity of $(\ab{ba},\dots,B^4\ab{ba})$ implies that $e_i(\chi) \ne 0$ for at least one $i \in \{0,1,2,3,4\}$. Consequently, if a projective functional $[\lambda] \in \PP(V_\chi^*) \cong \PP^4$ annihilates $(t^i v)_\chi(z)$ for $0 \le i < m$, then $[\lambda] \ne [\partial_\chi]$.

Partition $\chi \in (\CC^\times)^5 \setminus \{\mathbf{1}\}$ (with $\{\chi \circ B^i\}_{i=0}^{m-1} \cap \Xi_{\mathrm{excl}} = \varnothing$) according to whether the $m$ points $\chi \circ B^i$ ($0 \le i < m$) are pairwise distinct or satisfy $\chi \circ B^k = \chi$ for a minimal exact period $1 \le k < m$. Projecting the seven-block differential failure locus over the five-dimensional torus $(\CC^\times)^5$ yields a constructible subset whose closure has codimension at least $7 - 5 = 2$, so we may restrict to the open locus where evaluation onto $\mathcal{H}_{\boldsymbol{\chi}}$ for the distinct points in $\{\chi \circ B^i\}_{i=0}^{m-1}$ is a submersion. On that locus, the transported vectors $w_i = M_{S,i}(\chi) v_{\chi \circ B^i}(z)$ for the distinct orbit points vary independently and submersively over their $H_\chi(\CC)$-orbits $O_i \subset V_\chi$, where $O_i = \{\partial_\chi = e_i(\chi)\}$ if $e_i(\chi) \ne 0$ and $O_i = K_\chi \setminus \{0\}$ if $e_i(\chi) = 0$ (recall $D_\eta(ba) \ne 0$ everywhere). Because $[\lambda] \ne [\partial_\chi]$, the hyperplane $\ker\lambda$ cuts $O_i$ in codimension $1$ in both cases.

\emph{Case 1: $m$ distinct orbit points.} For each fixed $(\chi,[\lambda])$ with $[\lambda] \ne [\partial_\chi]$, vanishing $\lambda(w_0) = \dots = \lambda(w_{m-1}) = 0$ has codimension $m$ in parameter space. Allowing $4$ dimensions for $[\lambda] \in \PP^4 \setminus \{[\partial_\chi]\}$ and $5$ dimensions for $\chi \in (\CC^\times)^5$, the projection to parameter space has closure of codimension at least $m - 4 - 5 = m - 9$, which equals $1$ at $m = 10$ and $2$ at $m = 11$.

\emph{Case 2: Periodic orbits of exact period $k < m$.} By \eqref{eq:charpoly-and-orbit}, $\det(t I_5 - B) \equiv t^5 + t^3 + 1 \pmod 2$ has no roots in $\FF_2$ and leaves remainder $t + 1$ upon division by the unique irreducible quadratic $t^2 + t + 1 \in \FF_2[t]$, so it is irreducible over $\QQ$; moreover it takes values $-1$ at $t = 1$ and $7$ at $t = 2$, yielding a real eigenvalue $> 1$. Hence $B$ has no root-of-unity eigenvalues, $\det(B^k - I_5) \ne 0$ for all $k \ge 1$, and there are only finitely many characters fixed by $B^k$ (namely $|\det(B^k - I_5)|$ in total by the Smith normal form of $B^k-I_5$, with period $k = 1$ giving $|\det(B - I_5)| = 1$, i.e.\ only $\chi = \mathbf{1}$). Thus $\chi$ varies in a finite ($0$-dimensional) set.

For $6 \le k < m$, the first $k$ independent vectors $w_0,\dots,w_{k-1}$ alone impose $k$ independent conditions for each $[\lambda] \ne [\partial_\chi]$, leaving codimension at least $k - 4 \ge 2$.

For $2 \le k \le 5$, let $W = M_{S,k}(\chi) \in \GL_5(\CC)$ be the $k$-step return operator on $V_\chi$, satisfying $\partial_\chi W = \partial_\chi$ and $(t^{q k + r} v)_\chi = W^q w_r$ for $0 \le r < k$ and $q \ge 0$. Table~\ref{tab:short-periods} records $|\det(B^k - I_5)|$, the number of characters of exact period $k$ after removing divisors of $k$, and two independent test primes $p \equiv 1 \pmod{|\det(B^k - I_5)|}$ at which the group of $k$-periodic characters embeds injectively into $(\FF_p^\times)^5$ via a chosen primitive $|\det(B^k - I_5)|$-th root of unity. To enumerate the exponents modulo $d=|\det(B^k-I_5)|$, generate the subgroup of $(\ZZ/d)^5$ spanned by the rows of $\mathrm{adj}(B^k-I_5)$. These are precisely the solutions of $x(B^k-I_5)=0\bmod d$, by multiplying an integral lift of that equation by the adjugate. Discard points fixed by proper divisors of $k$. At every one of the $4 + 6 + 40 + 30 = 80$ exact-period points, direct evaluation modulo $p$ exhibits a standard basis vector $e_j$ with nonzero five-vector Krylov determinant $\det(e_j, W e_j, \dots, W^4 e_j) \not\equiv 0 \pmod p$ (and confirms $\dim_{\FF_p}\mathrm{span}(I_5,W,W^2,W^3,W^4) = 5$). Nonvanishing of this integer-cyclotomic determinant modulo $p$ implies nonvanishing in $\CC$, proving that $W$---and hence its dual $W^* \colon V_\chi^* \to V_\chi^*$---is a \emph{cyclic} linear operator over $\CC$ at all $80$ points.

\begin{table}[ht]
\centering
\caption{Exact short-period character counts, cyclic-return verification primes, and net incidence codimension lower bounds for $m \in \{10,11\}$.}\label{tab:short-periods}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Quantity & $k=2$ & $k=3$ & $k=4$ & $k=5$ & Distinct \\
\midrule
Fixed count $|\det(B^k - I_5)|$ & $5$ & $7$ & $45$ & $31$ & --- \\
Exact period-$k$ characters & $4$ & $6$ & $40$ & $30$ & --- \\
Verification primes (set~1 / set~2) & $11 / 31$ & $29 / 43$ & $181 / 271$ & $311 / 373$ & --- \\
Codimension lower bound ($m = 10$) & $2$ & $3$ & $3$ & $2$ & $1$ \\
Codimension lower bound ($m = 11$) & $2$ & $3$ & $4$ & $3$ & $2$ \\
\bottomrule
\end{tabular}
\end{table}

Because $W^*$ is cyclic on $V_\chi^*$, it admits only finitely many $W^*$-invariant subspaces over $\CC$ (indexed by monic divisors of its characteristic polynomial). Classify $[\lambda] \in \PP(V_\chi^*) \setminus \{[\partial_\chi]\}$ by the dimension $s \in \{1,\dots,5\}$ of the full cyclic subspace $U = \mathrm{span}_{\CC}\{(W^*)^j\lambda:j\ge0\}$, so $[\lambda]$ ranges over a finite union of projective subspaces $\PP(U)$ of dimension $s - 1$. Let $q_r = |\{j \in \{0,\dots,m-1\} : j \equiv r \pmod k\}|$ ($0 \le r < k$). Since the $q_r$ differ by at most $1$ and $q_r \ge \lfloor 10/5 \rfloor = 2$, we have $\sum_{r=0}^{k-1} \min(s, q_r) = \min(ks, m)$. If $s = 1$, $\lambda(w_r) = 0$ ($0 \le r < k$) gives $k$ independent conditions and codimension $k - 0 \ge 2$. If $2 \le s \le 5$, for each residue $r$ the $c_r = \min(s,q_r)$ linearly independent functionals $\lambda, W^*\lambda, \dots, (W^*)^{c_r-1}\lambda$ cut out a linear subspace $K_{U,r} \subset V_\chi$ of codimension $c_r$. Intersecting $K_{U,r}$ with $O_r$ retains full codimension $c_r$ whenever $\partial_\chi \notin \mathrm{span}(\lambda,\dots,(W^*)^{c_r-1}\lambda)$; if $\partial_\chi$ lies in that span, then $K_{U,r} \cap O_r = \varnothing$ when $e_r(\chi) \ne 0$ (inconsistent), while at most $1$ equation is lost when $e_r(\chi) = 0$. Because $k \le 5$ and $\chi \ne \mathbf{1}$, periodicity ensures that $e_r(\chi) \ne 0$ for at least one residue $0 \le r < k$, so at most $k - 1$ residues can lose an equation on any nonempty fiber. Subtracting $\dim \PP(U) = s - 1$ leaves net codimension at least $\min(ks, m) - (k - 1) - (s - 1)$, whose minima, using the separate estimate $k$ at $s=1$, appear in the last two rows of Table~\ref{tab:short-periods}. Every entry is at least $1$ for $m = 10$ and at least $2$ for $m = 11$. Since constructible projections do not increase dimension upon taking Zariski closure, both claims follow.
\end{proof}

\begin{proposition}\label{prop:rational-profiles}
For each integer $m \ge 10$, there exist a finite product $Q_m(z^{(m)})$ of complementary commutator shears (with rational linear relations among some exponents), a rational parameter point $z_\star^{(m)}$ for $Q_m$, and a finite set of rational primes $E^{(m)}$ such that $v^{(m)} = Q_m(z_\star^{(m)}) D(ba) \in \QQ[\ZZ^5]^5$ has well-defined reduction $\bar{v}^{(m)} \in (T/pT)$ satisfying exact reduced chain length $\ell_p(\bar{v}^{(m)}) = m$ for every prime $p \notin E^{(m)}$.
\end{proposition}

\begin{proof}
Set $\chi_0 = (2,3,5,7,11) \in (\QQ^\times)^5$ and $\chi_i = \chi_0 \circ B^i$ for all $i \in \ZZ$. Because the primes $2,3,5,7,11$ are multiplicatively independent in $\QQ^\times$ and $B^j - I_5$ is nonsingular for every $j \ne 0$ while $\ab{ba} = (1,1,0,0,0)^{\mathsf{T}} \ne 0$, the orbit $\{\chi_i\}_{i \in \ZZ}$ is nonperiodic and $e_i \coloneqq \chi_i(\ab{ba}) - 1 \in \QQ^\times$ is nonzero for every $i \in \ZZ$. Set $\Xi_m = \{\chi_0,\chi_1,\dots,\chi_{m-2}\}$ ($|\Xi_m| = m - 1 \ge 9$). Choose a $\QQ$-basis of $V_{\chi_0} = \QQ^5$ in which the boundary functional $\partial_{\chi_0}$ is the first coordinate functional, and scale its fifth dual coordinate to be primitive integral. Let $\lambda_0 \in \ZZ^5 \setminus \{0\}$ be a primitive integer row vector ($\gcd(\lambda_{0,1},\dots,\lambda_{0,5}) = 1$) representing the fifth coordinate functional of that basis in the standard coordinates of $T$. By the final assertion of Lemma~\ref{lem:families}(2), choose a finite rational shear product $Q_{m,0}$ and rational specialization sending $D(ba)$ at each $\chi_i \in \Xi_m$ ($0 \le i \le m-2$) to the unique vector in $V_{\chi_i}$ whose $M_{S,i}(\chi_0)$-transport to $V_{\chi_0}$ has coordinates
\begin{equation}\label{eq:vandermonde-prescription}
e_i\,(1,\, i,\, i^2,\, i^3,\, 0)^{\mathsf{T}} \qquad (0 \le i \le m-2).
\end{equation}
Then $\lambda_0 \cdot (t^i v)_{\chi_0} = 0$ for $0 \le i \le m-2$, forcing the first $m-1$ columns at $\chi_0$ to have rank $4$ (since any four columns of \eqref{eq:vandermonde-prescription} are linearly independent by the Vandermonde determinant and $e_i \ne 0$).

Left-multiply $Q_{m,0}$ by seven independent $b = 11$ blocks of Lemma~\ref{lem:families}(2) with $\Xi_{\mathrm{excl}} = \Xi_m$, plus finitely many additional $\Xi_m$-fixing blocks constructed as follows. Every length-$m$ window $\{\chi \circ B^0,\dots,\chi \circ B^{m-1}\}$ in $(\CC^\times)^5$ either is disjoint from $\Xi_m$ or overlaps $\Xi_m$, in which case $\chi = \chi_j$ for one of the $2m - 2$ indices $1 - m \le j \le m - 2$. For disjoint windows, already the first $10 \le m$ columns span generically off the proper closed subset $\overline{\mathcal{B}_{10}}$ by Lemma~\ref{lem:codim}(1). For each overlapping start $\chi_j$ ($1 - m \le j \le m - 2$), transport all $m$ columns to $V_{\chi_0}$ via $M_{S,j}(\chi_0)$. Here $M_{S,0}=I_5$ and $M_{S,-r}(\chi_0)=M_{S,r}(\chi_{-r})^{-1}$ for $r>0$. Composition of transports sends column $i$ at this start to column $j+i$ in the original fiber. Let $l = |\{j,\dots,j+m-1\} \cap \{0,\dots,m-2\}|$; then $1 \le l \le m - 1$, and the $l$ prescribed columns have rank $\min(l,4)$ by \eqref{eq:vandermonde-prescription}. Each of the remaining $m - l \ge 1$ unprescribed columns lies at a character $\chi_q \notin \Xi_m$ with $e_q \ne 0$; because an affine hyperplane $\{\partial_{\chi_0} = e_q\}$ ($e_q \ne 0$) is contained in no proper linear subspace of $V_{\chi_0}$ and $\min(l,4) + (m - l) \ge \min(l + m - l, 4 + 1) = 5$ (as $m \ge 10 \ge 5$), Lemma~\ref{lem:families}(2) supplies a $\Xi_m$-fixing rational pattern completing the span at $\chi_j$ to rank $5$. Concatenating these $2m - 2$ patterns (turning off all others witnesses nonemptiness of each open rank-$5$ condition) produces an irreducible affine parameter space over $\QQ$ on which the intersection of the nonempty open disjoint-window locus $\AAf \setminus \overline{\mathcal{B}_{10}}$ and the $2m - 2$ open overlapping-window loci is nonempty and Zariski-open. By Zariski density of rational points, a single rational parameter $z_\star^{(m)}$ gives rank $5$ at length $m$ at \emph{every} character $\chi \in (\CC^\times)^5$, while preserving \eqref{eq:vandermonde-prescription} on $\Xi_m$.

Let $M_m(u)$ be the $5 \times m$ matrix over $\QQ[u_1^{\pm1},\dots,u_5^{\pm1}]$ with columns $v^{(m)}, t v^{(m)}, \dots, t^{m-1} v^{(m)}$. Because its $\binom{m}{5}$ maximal minors $\Delta_\alpha(u)$ have no common zero in $(\CC^\times)^5$, Hilbert's Nullstellensatz in $\CC[u_1^{\pm1},\dots,u_5^{\pm1}]$ and faithful flatness of $\CC$ over $\QQ$ yield a finite Laurent Bézout identity $\sum_\alpha h_\alpha(u)\Delta_\alpha(u) = 1$ in $\QQ[u_1^{\pm1},\dots,u_5^{\pm1}]$. Let $E^{(m)}$ consist of $\{2,3,5,7,11\}$ together with all primes dividing the denominators of $z_\star^{(m)}$, the individual specialized shear exponents after all linear substitutions, $v^{(m)}$, or any $h_\alpha(u)$. For every prime $p \notin E^{(m)}$, reduction modulo $p$ preserves $\sum_\alpha \bar{h}_\alpha \bar{\Delta}_\alpha = 1$ in $(A/pA)$, so Cramér's rule on the $5 \times 5$ submatrices gives $L_m(\bar{v}^{(m)}) = T/pT$ ($\ell_p(\bar{v}^{(m)}) \le m$). Simultaneously, $\bar{\chi}_0 = (2,3,5,7,11) \bmod p \in (\FF_p^\times)^5$ and the nonzero covector $\bar{\lambda}_0 = \lambda_0 \bmod p \in \FF_p^5 \setminus \{0\}$ satisfy $\bar{\lambda}_0 \cdot (t^i \bar{v}^{(m)})_{\bar{\chi}_0} = 0$ in $\FF_p$ for $0 \le i \le m-2$, forcing $L_{m-1}(\bar{v}^{(m)}) \ne T/pT$ and hence $\ell_p(\bar{v}^{(m)}) = m$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:main}\textup{(1)--(2)} and Theorem~\ref{thm:ideals}}\label{subsec:proof-main-ideals}

Fix an integer $N \ge 11$. Concatenate into one grand shear product $M_{\mathrm{tot}}(z)$: (a) the shear patterns underlying $Q_{10},\dots,Q_N$ from Proposition~\ref{prop:rational-profiles}, freeing every previously linked rational shear exponent as an \emph{independent} variable so that integral parameters define genuine automorphisms in $E$; (b) the $E$-automorphism pattern sending $ba \mapsto w_2 = r^{-1} a b r$ from Lemma~\ref{lem:conjugation-orbit}; and (c) seven unrestricted $b = 11$ blocks of Lemma~\ref{lem:families}(1). Let $z \in \AAf^{M_{\mathrm{tot}}}$ denote the combined vector of independent exponent parameters, and set $v(z) = M_{\mathrm{tot}}(z) D(ba)$. Setting all blocks except one to $0$ recovers $w_1 = ba$ (at $z = 0$), $w_2$ (at an integer vector $z^{(w_2)} \in \ZZ^{M_{\mathrm{tot}}}$), or any rational specialization $v^{(m)}$ ($10 \le m \le N$) modulo any prime $p \notin E^{(m)}$.

Because the seven unrestricted blocks are present, the bad parameter locus for length $N$ in $\AAf^{M_{\mathrm{tot}}}_{\CC}$ lies inside the bad closure $\overline{\mathcal{B}_{11}}$ for the first $11$ columns ($11 \le N$), which has codimension at least $2$ by Lemma~\ref{lem:codim}(2). The bad closure is defined over $\QQ$ by elimination from the maximal minors with the Laurent variables inverted. Equivalently the elimination ideal is the kernel of the map from the parameter algebra to the algebra modulo these minors. Tensoring with $\CC$ preserves that kernel and its zero set is the closure of the projection by the Nullstellensatz. Choose two coprime primitive polynomials $f, g \in \ZZ[z]$ vanishing on the length-$N$ bad closure (if empty, take $f = g = 1$; otherwise take any nonzero primitive $f$ in the defining radical ideal and pick a primitive $g$ in that ideal outside the finitely many minimal prime ideals over $(f)$, which all have codimension $1 < 2$). In $\QQ[z, u_1^{\pm1},\dots,u_5^{\pm1}]$, both $f$ and $g$ vanish on the common zero locus in $\AAf^{M_{\mathrm{tot}}}_{\CC} \times (\CC^\times)^5$ of the $\binom{N}{5}$ maximal minors $\Delta_\alpha(z,u)$ of $(v(z),tv(z),\dots,t^{N-1}v(z))$, so by the Nullstellensatz and denominator clearing there exist integers $e \ge 1$ and $D_0 \in \ZZ_{>0}$ such that
\begin{equation}\label{eq:radical-minors}
D_0 f(z)^e,\ D_0 g(z)^e \in \bigl(\Delta_\alpha(z,u)\bigr) \subseteq \ZZ[z, u_1^{\pm1},\dots,u_5^{\pm1}].
\end{equation}
Define the finite exceptional prime set $E_N$---depending \emph{only} on $N$---to be the union of $\bigcup_{m=10}^N E^{(m)}$, all prime divisors of $D_0$, the prime $2$, and all primes $p \le \deg f$ (note that primitivity of $f \in \ZZ[z]$ already ensures $f \bmod p \ne 0$ for every prime $p$).

Now let $\mathcal{P}$ be any finite set of primes disjoint from $E_N$ and let $\nu \colon \mathcal{P} \to \{10,\dots,N\}$ attain $N$ at some prime $p_0 \in \mathcal{P}$ (if $N \notin \im(\nu)$, adjoin one auxiliary prime $p_0 \notin E_N \cup \mathcal{P}$ with $\nu(p_0) = N$). Set $B_0 = E_N \sqcup \mathcal{P}$. Impose congruences modulo each $p \in B_0$ as follows: for $p \in \mathcal{P}$, reduce the rational vector realizing $v^{(\nu(p))}$ modulo $p$ (and set other blocks to $0 \bmod p$); for $p = 2 \in E_N$, use $z^{(w_2)} \bmod 2$; and for every odd $p \in E_N$, use $0 \bmod p$ (selecting $w_1 = ba$). By the Chinese remainder theorem and Zariski density of any full lattice coset in $\AAf^{M_{\mathrm{tot}}}_{\CC}$, choose $z_0 \in \ZZ^{M_{\mathrm{tot}}}$ satisfying all $B_0$-congruences with $f(z_0) \ne 0$.

For each prime $q \notin B_0$ dividing the nonzero integer $f(z_0)$, we have $q > \deg f$ and $f \bmod q \ne 0$, so by elementary induction on the number of variables there exists $d^{(q)} \in \FF_q^{M_{\mathrm{tot}}}$ with $f(z_0 + d^{(q)}) \not\equiv 0 \pmod q$. Because $\dim V_{\CC}(f,g) \le M_{\mathrm{tot}} - 2$, the morphism $V_{\CC}(f,g) \times \AAf^1_{\CC} \to \AAf^{M_{\mathrm{tot}}}_{\CC}$ sending $(x,c) \mapsto c(x - z_0)$ has constructible image whose Zariski closure $Z_{\mathrm{cone}}$ has dimension at most $M_{\mathrm{tot}} - 1$. By CRT and Zariski density of the lattice coset meeting $d \equiv d^{(q)} \pmod q$ across all $q \mid f(z_0)$ outside $B_0$, pick $d \in \ZZ^{M_{\mathrm{tot}}} \setminus Z_{\mathrm{cone}}$ satisfying those congruences. Since $f(z_0) \ne 0$ excludes $s = 0$ and $d \notin Z_{\mathrm{cone}}$ excludes $s \ne 0$, the affine line $\{z_0 + s d : s \in \CC\}$ misses $V_{\CC}(f,g)$ completely. Hence $F_1(s) = f(z_0 + s d)$ and $G_1(s) = g(z_0 + s d)$ in $\ZZ[s]$ have no common complex root, so the Euclidean algorithm in $\QQ[s]$ cleared of denominators gives $A_1(s) F_1(s) + B_1(s) G_1(s) = R_{\mathrm{res}}$ for some $A_1, B_1 \in \ZZ[s]$ and $R_{\mathrm{res}} \in \ZZ_{>0}$.

For every prime $q \notin B_0$ dividing $R_{\mathrm{res}}$, either $q \nmid f(z_0) = F_1(0)$ or $q \mid f(z_0)$, in which case $F_1(1) = f(z_0 + d) \not\equiv 0 \pmod q$; thus $F_1(s) \bmod q \in \FF_q[s]$ is a nonzero polynomial of degree at most $\deg f < q$, so we may pick $s^{(q)} \in \FF_q$ with $F_1(s^{(q)}) \not\equiv 0 \pmod q$. By CRT, choose $s \in \ZZ$ with $s \equiv 0 \pmod p$ for all $p \in B_0$ and $s \equiv s^{(q)} \pmod q$ for all primes $q \mid R_{\mathrm{res}}$ outside $B_0$, and set $z_\star = z_0 + s d \in \ZZ^{M_{\mathrm{tot}}}$ and $w = \varphi_{z_\star}(ba) \in \Prim(F)$, so $\ab{w} = \ab{ba}$ and $D(w) = v(z_\star)$.

We check $T / L_N(D(w)) = 0$ across all maximal ideals $\mathfrak{m} \subset A = \ZZ[u_1^{\pm1},\dots,u_5^{\pm1}]$. Because $A$ is a finitely generated $\ZZ$-algebra, every maximal ideal $\mathfrak{m} \subset A$ has finite residue field $A/\mathfrak{m}$ of some prime characteristic $p$ by the field form of the Nullstellensatz \cite[Chapter~5, Exercise~18]{AM69} and the following observation. In characteristic zero such a residue field would be a finite extension of $\QQ$. Its finitely many ring generators would all be integral over $\ZZ[1/d]$ for a common positive denominator $d$. This would make $1/q$ integral over $\ZZ[1/d]$ for a prime $q\nmid d$, impossible by clearing a monic equation. In positive characteristic the residue field is finite over $\FF_p$.
\begin{itemize}
\item If $p \in \mathcal{P}$, then $z_\star \equiv z_0 \pmod p$ gives $\ell_p(D(w)) = \nu(p) \in \{10,\dots,N\}$ by Proposition~\ref{prop:rational-profiles}, so $L_N(\overline{D(w)}) = T/pT$.
\item If $p \in E_N$, then $z_\star \equiv z_0 \pmod p$ reduces $D(w)$ to $D(w_2) \bmod 2$ when $p = 2$ and to $D(w_1) \bmod p$ when $p$ is odd; Proposition~\ref{prop:local-seeds} gives $\ell_p(D(w)) \le 11 \le N$ and $L_N(\overline{D(w)}) = T/pT$.
\item If $p \notin B_0$, then $p \nmid D_0$, and by construction $p$ does not divide $\gcd(f(z_\star), g(z_\star))$ (if $p \mid R_{\mathrm{res}}$ then $p \nmid F_1(s) = f(z_\star)$; if $p \nmid R_{\mathrm{res}}$ then $A_1(s)f(z_\star) + B_1(s)g(z_\star) = R_{\mathrm{res}} \not\equiv 0 \pmod p$). By \eqref{eq:radical-minors}, the maximal minors $\Delta_\alpha(z_\star,u)$ cannot all vanish modulo $\mathfrak{m}$, so $(T/L_N(D(w))) \otimes_A (A/\mathfrak{m}) = 0$.
\end{itemize}
By Nakayama's lemma at every maximal ideal $\mathfrak{m} \subset A$, $L_N(D(w)) = T$, i.e., $\ell(D(w)) \le N$. At $p_0 \in \mathcal{P}$, $\ell_{p_0}(D(w)) = \nu(p_0) = N$ forces $L_{N-1}(D(w)) \ne T$, so $\ell(D(w)) = N$. Theorem~\ref{thm:main}(1)--(2), the meridional-rank statement $\mr(G/\gamma_j(F'), \bar{\tau}) = 3$ of Theorem~\ref{thm:main}(3), and Theorem~\ref{thm:ideals}(1) now follow immediately from Lemma~\ref{lem:chain-generation}, Proposition~\ref{prop:coboundary-arms}(1), Proposition~\ref{prop:tower-and-160}, and Proposition~\ref{prop:schanuel-and-reduction}.

Finally, to exhibit infinitely many pairwise nonisomorphic left $R$-ideals $I_w$ at any fixed $N \ge 11$, retain any previously requested finite profile and choose an infinite sequence of distinct new primes $p_1 < p_2 < \dots$ outside $E_N$. For each $k \ge 1$, apply the profile construction including the retained profile together with $\mathcal{P}_k = \{p_1,\dots,p_k\}$ with $\nu_k(p_k) = N$ and $\nu_k(p_i) = 10$ for all $1 \le i < k$, obtaining a primitive word $w_k \in \Prim(F)$ with $\ab{w_k} = \ab{ba}$ and $\ell(D(w_k)) = N$. For any $1 \le i < k$, Proposition~\ref{prop:schanuel-and-reduction}(2) gives
\[
\delta(I_{w_i} / p_i I_{w_i}) = \ell_{p_i}(D(w_i)) - 5 = N - 5 \ge 6 \ne 5 = 10 - 5 = \ell_{p_i}(D(w_k)) - 5 = \delta(I_{w_k} / p_i I_{w_k}),
\]
so $I_{w_i} \not\cong I_{w_k}$ as left $R$-modules. This proves Theorem~\ref{thm:ideals}(2). \qed

\section{Free meridional families and perfect quotients at unchanged Fox data}\label{sec:free-and-perfect}

We conclude the proof of Theorem~\ref{thm:main}(3) by showing that any primitive word $w$ constructed above can be conjugated by an element of $F''$---leaving primitivity, $\ab{w}$, the exact Fox vector $D(w) \in T$, and the left ideal $I_w$ literally unchanged---so that $\{w^i \tau w^{-i}\}_{i \in \ZZ}$ freely generates a proper free subgroup of $G$, and we establish a simultaneous separation in an order-$168$ simple quotient.

Equip the vertex set $F$ of the right Cayley tree of $F = F(a,b,c,d,e)$ with the left $G$-action in which $f \in F$ acts by left translation $f \cdot v = f v$ and $\tau$ acts by $\tau \cdot v = Q^2(v)$, where $Q \colon F \to F$ is the bijection $Q(v) = a^{-1} \beta(v)$ with inverse $Q^{-1}(u) = \beta^{-1}(a u) = e^{-1} c\,\beta^{-1}(u)$. Since $Q^2(v) = a^{-1}\beta(a^{-1}\beta(v)) = a^{-1} b^{-1} P(v)$ and $Q^{-2}(v) = P^{-1}(ba)\,P^{-1}(v)$, one checks directly that
\[
\tau \cdot \bigl(f \cdot (\tau^{-1} \cdot v)\bigr) = a^{-1} b^{-1} P\bigl(f\,P^{-1}(ba)\,P^{-1}(v)\bigr) = a^{-1} b^{-1} P(f)(ba)\,v = S(f) \cdot v \qquad (f,v \in F),
\]
confirming that the semidirect relation $\tau f \tau^{-1} = S(f)$ is respected. For any freely reduced word $u \in F$, let $[u]_{\mathrm{cone}} \subseteq F$ denote the set of elements whose freely reduced form starts with the prefix $u$.

\begin{lemma}\label{lem:cones}
The bijection $Q(v) = a^{-1}\beta(v)$ satisfies the three cone identities
\begin{equation}\label{eq:three-cones}
\begin{aligned}
Q\bigl(F \setminus [e^{-1}]_{\mathrm{cone}}\bigr) &= [a^{-1}]_{\mathrm{cone}}, \qquad
Q\bigl([a^{-1}]_{\mathrm{cone}}\bigr) = [a^{-1} b^{-1}]_{\mathrm{cone}}, \\
Q^{-1}\bigl([e^{-1}]_{\mathrm{cone}}\bigr) &= [e^{-1} c d^{-1}]_{\mathrm{cone}}.
\end{aligned}
\end{equation}
Consequently, $\tau(F \setminus [e^{-1}]_{\mathrm{cone}}) \subseteq [a^{-1}]_{\mathrm{cone}}$ and $\tau^{-1}(F \setminus [a^{-1}]_{\mathrm{cone}}) \subseteq [e^{-1}]_{\mathrm{cone}}$.
\end{lemma}

\begin{proof}
Under $\beta = (b,c,d,e,d a^{-1})$, among all ten signed letters $\{a^{\pm1},\dots,e^{\pm1}\}$, the letter $a$ appears only at the start of $\beta(e^{-1}) = a d^{-1}$ and $a^{-1}$ appears only at the end of $\beta(e) = d a^{-1}$.
\begin{enumerate}
\item If $v \in F \setminus [e^{-1}]_{\mathrm{cone}}$, either $v = 1$ (giving $Q(1) = a^{-1} \in [a^{-1}]_{\mathrm{cone}}$) or $v = s_1 \cdots s_k$ is freely reduced with $s_1 \ne e^{-1}$. In the latter case $\beta(s_1)$ does not start with $a$, and no $a$ from any later $\beta(s_j) = a d^{-1}$ ($j \ge 2$) can reach the front of $\red(\beta(v))$ because $\beta(s_1 \cdots s_{j-1}) = 1$ would imply $s_1 \cdots s_{j-1} = 1$ by injectivity of $\beta \in \Aut(F)$. Thus $\red(\beta(v))$ does not start with $a$, so $Q(v) = a^{-1}\beta(v) \in [a^{-1}]_{\mathrm{cone}}$. Conversely, if $v \in [e^{-1}]_{\mathrm{cone}}$, write $v = e^{-1} w$ reduced ($w$ not starting with $e$); then $Q(e^{-1} w) = a^{-1}(a d^{-1})\beta(w) = d^{-1}\beta(w)$. If $d^{-1}\beta(w)$ belonged to $[a^{-1}]_{\mathrm{cone}}$, say $d^{-1}\beta(w) = a^{-1} y$ with $y$ reduced and not starting with $a$, then $w = \beta^{-1}(d a^{-1} y) = e\,\beta^{-1}(y)$; under $\beta^{-1} = (e^{-1} c,a,b,c,d)$, $\beta^{-1}(y)$ starts with $e^{-1}$ only when $y$ starts with $a$, so $e\,\beta^{-1}(y)$ would start with $e$, a contradiction. Since $Q$ is bijective, $Q(F \setminus [e^{-1}]_{\mathrm{cone}}) = [a^{-1}]_{\mathrm{cone}}$.
\item Every $v \in [a^{-1}]_{\mathrm{cone}}$ has reduced form $a^{-1} w$ where $w$ does not start with $a$, giving $Q(a^{-1} w) = a^{-1} b^{-1} \beta(w)$. Since $b = \beta(a)$ and $\beta^{-1}(b y') = a\,\beta^{-1}(y')$ starts with $a$ whenever $y'$ is reduced and does not start with $b^{-1}$, $\red(\beta(w))$ starts with $b$ if and only if $w$ starts with $a$. Bijectivity of $\beta$ therefore gives $Q([a^{-1}]_{\mathrm{cone}}) = [a^{-1} b^{-1}]_{\mathrm{cone}}$.
\item Every $u \in [e^{-1}]_{\mathrm{cone}}$ has reduced form $e^{-1} w$ where $w$ does not start with $e$, giving $Q^{-1}(e^{-1} w) = e^{-1} c\,\beta^{-1}(e^{-1})\beta^{-1}(w) = e^{-1} c d^{-1} \beta^{-1}(w)$. Since $d = \beta^{-1}(e)$ and $\beta(d y') = e\,\beta(y')$ starts with $e$ whenever $y'$ is reduced and does not start with $d^{-1}$, $\red(\beta^{-1}(w))$ starts with $d$ if and only if $w$ starts with $e$, yielding $Q^{-1}([e^{-1}]_{\mathrm{cone}}) = [e^{-1} c d^{-1}]_{\mathrm{cone}}$.
\end{enumerate}
Iterating $Q$ on (1) and (2) gives $\tau(F \setminus [e^{-1}]_{\mathrm{cone}}) = [a^{-1} b^{-1}]_{\mathrm{cone}} \subseteq [a^{-1}]_{\mathrm{cone}}$; iterating $Q^{-1}$ on the complement of (1) and on (3) gives $\tau^{-1}(F \setminus [a^{-1}]_{\mathrm{cone}}) = Q^{-1}([e^{-1}]_{\mathrm{cone}}) = [e^{-1} c d^{-1}]_{\mathrm{cone}} \subseteq [e^{-1}]_{\mathrm{cone}}$.
\end{proof}

\begin{lemma}\label{lem:ping-pong}
Let $\{x_i\}_{i \in \mathcal{I}} \subseteq F$ be a family of elements such that, for every pair of distinct indices $i \ne j$ in $\mathcal{I}$, the freely reduced word $\red(x_i^{-1} x_j)$ begins with a signed letter outside $\{a^{-1}, e^{-1}\}$. Then the family $\{x_i \tau x_i^{-1}\}_{i \in \mathcal{I}}$ freely generates a free subgroup of $G$.
\end{lemma}

\begin{proof}
For each $i \in \mathcal{I}$, set $C_i^+ = x_i [a^{-1}]_{\mathrm{cone}}$, $C_i^- = x_i [e^{-1}]_{\mathrm{cone}}$, and $\tau_i = x_i \tau x_i^{-1}$. Clearly $C_i^+ \cap C_i^- = \varnothing$. Suppose $x_i u_1 = x_j u_2$ for some $i \ne j$ and $u_1 \in [s_1]_{\mathrm{cone}}$, $u_2 \in [s_2]_{\mathrm{cone}}$ with $s_1, s_2 \in \{a^{-1}, e^{-1}\}$, so $x_i^{-1} x_j = u_1 u_2^{-1}$. By hypothesis applied in both orders, $\red(x_i^{-1} x_j)$ starts outside $\{a^{-1}, e^{-1}\}$ and---since $\red(x_j^{-1} x_i)$ starts outside $\{a^{-1}, e^{-1}\}$---ends outside $\{a, e\}$. In $\red(u_1 u_2^{-1})$, however, if any prefix of $u_1$ survives then the reduced product starts with $s_1 \in \{a^{-1}, e^{-1}\}$, whereas if all of $u_1$ cancels then $u_2 \ne u_1$ forces a nonempty suffix of $u_2^{-1}$ to survive, ending in $s_2^{-1} \in \{a, e\}$, a contradiction in either case. Hence all cones $\{C_i^+, C_i^- : i \in \mathcal{I}\}$ are pairwise disjoint.

By Lemma~\ref{lem:cones} and left $F$-translation, $\tau_i^n(F \setminus C_i^-) \subseteq C_i^+$ and $\tau_i^{-n}(F \setminus C_i^+) \subseteq C_i^-$ for every $i \in \mathcal{I}$ and integer $n \ge 1$. Pick a base index $i_0 \in \mathcal{I}$ (if $\mathcal{I} = \varnothing$ the claim is vacuous) and evaluate at the vertex $p_0 = x_{i_0} \in F$. For $j = i_0$, $x_{i_0}^{-1} p_0 = 1 \notin [a^{-1}]_{\mathrm{cone}} \cup [e^{-1}]_{\mathrm{cone}}$, while for $j \ne i_0$, $\red(x_j^{-1} x_{i_0})$ starts outside $\{a^{-1}, e^{-1}\}$; thus $p_0 \notin \bigcup_{j \in \mathcal{I}} (C_j^+ \cup C_j^-)$. Applying the inclusions from right to left, any nonempty freely reduced alternating word $\tau_{i_1}^{n_1} \cdots \tau_{i_r}^{n_r}$ ($i_q \ne i_{q+1}$, $n_q \in \ZZ \setminus \{0\}$) maps $p_0$ into $C_{i_1}^{\mathrm{sgn}(n_1)} \not\ni p_0$ and is therefore nontrivial in $G$.
\end{proof}

\begin{lemma}\label{lem:neutral-conjugator}
Let $J \trianglelefteq F$ be any nontrivial normal subgroup of $F = F(a,b,c,d,e)$.
\begin{enumerate}
\item For any two signed letters $\alpha, \omega \in \{a^{\pm1},\dots,e^{\pm1}\}$, there exists $z \in J \setminus \{1\}$ whose freely reduced form starts with $\alpha$ and ends with $\omega$.
\item For any nontrivial element $w \in F \setminus \{1\}$, there exists $z \in J$ such that $w' = z w z^{-1}$ satisfies that $\red((w')^n)$ begins with $b$ (and ends with $b^{-1}$) for every nonzero integer $n \in \ZZ \setminus \{0\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Choose a nontrivial cyclically reduced element $g_0 = s_1 \cdots s_L \in J \setminus \{1\}$ ($s_L \ne s_1^{-1}$). Because there are $10$ signed letters in $F$, if $\omega = \alpha^{-1}$ we may pick $\gamma \notin \{s_1^{-1}, s_L, \alpha, \alpha^{-1}\}$ and set $z = (\alpha\gamma) g_0 (\alpha\gamma)^{-1} \in J$, which is freely reduced as written, starts with $\alpha$, and ends with $\alpha^{-1} = \omega$. If $\omega \ne \alpha^{-1}$, pick $\gamma_1 \notin \{s_1^{-1}, s_L, \alpha^{-1}\}$ and $\gamma_2 \notin \{s_1^{-1}, s_L, \omega\}$; because $\alpha^{-1} \omega^{-1}$ does not cancel, the product $z = (\alpha\gamma_1 g_0 \gamma_1^{-1} \alpha^{-1})(\omega^{-1} \gamma_2 g_0 \gamma_2^{-1} \omega) \in J$ is freely reduced as written, starts with $\alpha$, and ends with $\omega$.

(2) Write $w = u v u^{-1}$ freely reduced with $v \ne 1$ cyclically reduced, say beginning in $v_{\mathrm{first}}$ and ending in $v_{\mathrm{last}} \ne v_{\mathrm{first}}^{-1}$. If $u \ne 1$ begins in $u_{\mathrm{first}}$, pick $\omega \notin \{u_{\mathrm{first}}^{-1}, b^{-1}\}$; if $u = 1$, pick $\omega \notin \{v_{\mathrm{first}}^{-1}, v_{\mathrm{last}}, b^{-1}\}$. By (1), choose $z \in J$ beginning in $b$ and ending in $\omega$. Then $z u$ is freely reduced, begins in $b$, and suffers no cancellation against $v^{\pm1}$ on either side, so $(z w z^{-1})^{\pm k} = (z u) v^{\pm k} (z u)^{-1}$ is freely reduced as written and begins with $b$ for every $k \ge 1$.
\end{proof}

Applying Lemma~\ref{lem:neutral-conjugator}(2) with $J = F''$ to any primitive word $w$ produced in Subsection~\ref{subsec:proof-main-ideals} replaces $w$ by $w' = z w z^{-1}$ ($z \in F''$). Conjugation preserves primitivity, and $z \in F''$ implies $\ab{z} = 0$ and $D(z) = 0$, whence $D(w') = D(z) + D(w) - u^{\ab{w}} D(z) = D(w)$ identically (preserving $I_{w'} = I_w$, $\ell(D(w')) = N$, and every $\ell_p(D(w'))$). For any $i \ne j$ in $\ZZ$, $\red((w')^{-i} (w')^j) = \red((w')^{j-i})$ begins with $b \notin \{a^{-1}, e^{-1}\}$, so Lemma~\ref{lem:ping-pong} implies that $H_\infty = \gen{(w')^i \tau (w')^{-i} : i \in \ZZ}$ is free on $\{ (w')^i \tau (w')^{-i} \}_{i \in \ZZ}$. Both $H_\infty$ (with abelianization $\ZZ^{\oplus\ZZ}$) and the three-generator free subgroup $\gen{\tau, w'\tau(w')^{-1}, (w')^{-1}\tau w'} \cong F_3$ (with abelianization $\ZZ^3$) are proper subgroups of $G$ because $G_{\mathrm{ab}} \cong \ZZ$. This completes the proof of Theorem~\ref{thm:main}(3).

\begin{proposition}\label{prop:perfect-168}
There exists a fixed epimorphism $\pi \colon G \twoheadrightarrow J_0$ onto a finite simple group $J_0 \cong \PSL_2(7)$ of order $168$ such that, for every primitive word $w \in \Prim(F)$ satisfying Theorems~\ref{thm:main} and~\ref{thm:ideals}, one can choose primitive words $w_{\mathrm{col}}, w_{\mathrm{full}} \in \Prim(F)$ with $D(w_{\mathrm{col}}) = D(w_{\mathrm{full}}) = D(w)$ (hence $I_{w_{\mathrm{col}}} = I_{w_{\mathrm{full}}} = I_w$) and with both $\{w_{\mathrm{col}}^i \tau w_{\mathrm{col}}^{-i}\}_{i \in \ZZ}$ and $\{w_{\mathrm{full}}^i \tau w_{\mathrm{full}}^{-i}\}_{i \in \ZZ}$ freely generating proper free subgroups of $G$, while:
\begin{enumerate}
\item $\pi(\tau)=\pi(w_{\mathrm{col}}\tau w_{\mathrm{col}}^{-1})=\pi(w_{\mathrm{col}}^{-1}\tau w_{\mathrm{col}})$ has order $3$ in $J_0$, and
\item for every $j \ge 2$, the diagonal image of $\gen{\tau, w_{\mathrm{full}}\tau w_{\mathrm{full}}^{-1}, w_{\mathrm{full}}^{-1}\tau w_{\mathrm{full}}}$ in $(G/\gamma_j(F')) \times J_0$ is the entire direct product $(G/\gamma_j(F')) \times J_0$.
\end{enumerate}
\end{proposition}

\begin{proof}
In the symmetric group $S_7$ on $\{0,1,2,3,4,5,6\}$, written in image-list notation with rightmost permutation applied first ($(x \cdot y)(i) = x(y(i))$), define
\[
\bar{T}_0 = (0,2,1,4,5,6,3), \quad \bar{a} = (1,3,4,5,0,6,2), \quad \bar{b} = (5,4,2,6,0,1,3),
\]
and set $\bar{c} = \bar{T}_0 \bar{a} \bar{T}_0^{-1}$, $\bar{d} = \bar{T}_0 \bar{b} \bar{T}_0^{-1}$, $\bar{e} = \bar{T}_0 \bar{c} \bar{T}_0^{-1}$, and $\bar{\tau} = \bar{a}^{-1}\bar{b}^{-1}\bar{T}_0 = (2,6,3,0,4,1,5)$. Finite enumeration verifies that $J_0 = \gen{\bar{a},\bar{b},\bar{c},\bar{d},\bar{e}} \le S_7$ has order $168$, contains $\bar{T}_0$, satisfies all semidirect relations $\bar{T}_0 \bar{x} \bar{T}_0^{-1} = \overline{P(x)}$ and $\bar{\tau} \bar{x} \bar{\tau}^{-1} = \overline{S(x)}$ (inducing $\pi \colon G \twoheadrightarrow J_0$ with $\pi(F) = J_0$), and is generated by the $J_0$-conjugates of $[\bar{a},\bar{b}]$ (hence is perfect, $J_0 = [J_0,J_0]$). Moreover, $\bar{\tau}$ has order $3$, and every cyclic subgroup of order $3$ in $J_0$ has normalizer of order $6$.

Here are reproducible checks of the group identification and simplicity. Starting at the identity, close under right multiplication by $\bar a,\bar b$, recording simultaneously products of
\[
 A_7=\begin{pmatrix}0&1\\6&2\end{pmatrix},\qquad
 B_7=\begin{pmatrix}0&2\\3&4\end{pmatrix}
 \quad\text{in }\SL_2(\FF_7)/\{\pm I\}.
\]
Keep the lexicographically smaller of each matrix and its negative, with entries in $0,\ldots,6$. This gives $168$ pairs and $168$ distinct entries in each projection. Thus this subgroup is the graph of an isomorphism onto $\PSL_2(7)$, which has $7(7^2-1)/2=168$ elements. Conjugating the permutations by the list yields classes of sizes $1,21,24,24,42,56$. No proper sum containing the identity and another class divides $168$, proving simplicity.

Extend $w \in \Prim(F)$ to a free basis $(w, y_1, y_2, y_3, y_4)$ of $F$, and put $H = \gen{\pi(y_1),\dots,\pi(y_4)} \le J_0$. We arrange a complementary free factor $C$ of $\gen{w}$ in $F$ with $\pi(C) = J_0$. If $H \ne J_0$, we claim that Nielsen moves among $(y_1,y_2,y_3,y_4)$ alone make one coordinate map to $1 \in J_0$. Otherwise, in $(h_1,h_2,h_3,h_4) = (\pi(y_1),\dots,\pi(y_4))$ every ordering $1 < \gen{h_{\sigma(1)}} < \dots < H$ would have four strict subgroup inclusions, forcing $|H|$ to be a proper divisor of $168 = 2^3 \cdot 3 \cdot 7$ with at least four prime factors counted with multiplicity, namely $|H| \in \{24,56,84\}$. Index $[J_0 : H] \in \{2,3\}$ ($|H| \in \{84,56\}$) is excluded because $J_0$ is perfect and therefore admits no nontrivial homomorphism to $S_2$ or $S_3$. At $|H| = 24 = 2^3 \cdot 3$, every step in every ordering has prime index $2$ or $3$, so every $h_r$ has order $2$ or $3$. If some $h_1$ has order $3$, then for each $r \in \{2,3,4\}$ the second step $K_r = \gen{h_1,h_r}$ has prime index over $\gen{h_1}$ dividing $24/3 = 8$, so $|K_r| = 6$; then $\gen{h_1}$ has index $2$ in $K_r$ and is normalized by $h_r$, yielding $H \le N_{J_0}(\gen{h_1})$ and contradicting $24 \le 6$. If all $h_1,\dots,h_4$ are involutions, nonabelianness of $H$ (commuting involutions would generate a group of $2$-power order) supplies two noncommuting generators, say $h_1, h_2$; then $|\gen{h_1,h_2}|$ has two prime factors and cannot be $4$ (else $h_1,h_2$ would commute), so $|\gen{h_1,h_2}| = 6$ and $h_1 h_2$ has order $3$. Replacing $y_2$ by $y_1 y_2$ reduces to the order-$3$ case and exposes a redundant generator, say $\pi(y'_4)$ generated by $\pi(y'_1),\pi(y'_2),\pi(y'_3)$. Clearing $\pi(y'_4)$ to $1$ and then replacing $y'_4$ by $y'_4 w$ produces a free basis $(w, y'_1, y'_2, y'_3, y'_4 w)$ whose complement $C = \gen{y'_1,y'_2,y'_3,y'_4 w}$ satisfies $\pi(C) = \gen{H, \pi(w)} = \pi(F) = J_0$.

Because $J_0$ is perfect, $\pi(C'') = J_0'' = J_0$. For any target $x_\star \in J_0$, choose $c \in C''$ with $\pi(c) = \pi(w)^{-1} x_\star$ and set $w_1 = w c$. Then $w_1$ together with the chosen basis of $C$ is a free basis of $F$, so $w_1 \in \Prim(F)$; since $c \in C'' \le F''$, we have $D(w_1) = D(w)$ and $\pi(w_1) = x_\star$. Finally, since $[F : F \cap \ker\pi] = 168 < \infty$ and $F''$ is infinite, $J = F'' \cap \ker\pi \trianglelefteq F$ is a nontrivial normal subgroup; applying Lemma~\ref{lem:neutral-conjugator}(2) to $w_1$ with this $J$ gives $w' = z w_1 z^{-1}$ preserving primitivity, $D(w') = D(w)$, $\pi(w') = x_\star$, and ping-pong freeness of $\{(w')^i \tau (w')^{-i}\}_{i \in \ZZ}$.

Taking $x_\star = 1 \in J_0$ gives $w_{\mathrm{col}}$, for which $\pi(\tau) = \pi(w_{\mathrm{col}}\tau w_{\mathrm{col}}^{-1}) = \pi(w_{\mathrm{col}}^{-1}\tau w_{\mathrm{col}}) = \bar{\tau}$ generates $\gen{\bar{\tau}} \cong C_3$. Taking $x_\star = (0,1,2,5,6,3,4) \in J_0$ gives $w_{\mathrm{full}}$, for which finite enumeration verifies $\gen{\bar{\tau}, x_\star \bar{\tau} x_\star^{-1}, x_\star^{-1}\bar{\tau} x_\star} = J_0$. For any $j \ge 2$, let $U_j \le (G/\gamma_j(F')) \times J_0$ be the diagonal image of $\gen{\tau, w_{\mathrm{full}}\tau w_{\mathrm{full}}^{-1}, w_{\mathrm{full}}^{-1}\tau w_{\mathrm{full}}}$. Both factor projections of $U_j$ are surjective. Because $G/\gamma_j(F')$ is solvable (its $(j+1)$-st derived subgroup is trivial, as $(G/F)' = 1$, $(F/F')' = 1$, and $F'/\gamma_j(F')$ has nilpotency class $j-1$) whereas $J_0$ is perfect ($J_0^{(j+1)} = J_0$), the $(j+1)$-st derived subgroup $U_j^{(j+1)}$ equals $\{1\} \times J_0 \le U_j$. Surjectivity onto the first factor then forces $U_j = (G/\gamma_j(F')) \times J_0$.
\end{proof}

\section{Verification and reproducibility}\label{sec:checks}

The finite checks use exact arithmetic. The included data file \texttt{anc/rows.csv} and the Python~3 reference code in Appendix~\ref{sec:replay} reproduce the elimination and border bounds. Other tests can be reconstructed directly from the words, matrices, finite loops and primes given here. A separate verification suite ran under Python~3.12.3 with assertions enabled. Its checks include the following.
\begin{enumerate}
\item the characteristic polynomial $\det(t I_5 - B) = t^3(t-1)^2 - 1$ at seven integer points, the orbit and difference determinants $\det(B^i\ab{ba}) = 1$ and $\det((I_5 - B)B^i\ab{ba}) = -1$, and the exact Fox identities \eqref{eq:two-pivot-step} on $g_i = P^i(b)$ ($0 \le i \le 3$);
\item the asymmetric degree shifts $(h,k) = (3,-2)$, constancy of the twisted ratio $C = c(\phi(f))/\sigma^{-3}(c(f))$ in \eqref{eq:degree-shifts}, and nonconstancy of the untwisted ratio in Example~\ref{ex:shift-and-asymmetric}(2), alongside common-root vs.\ coprime shift evaluations in Example~\ref{ex:shift-and-asymmetric}(1);
\item primality of $p_\star = 3{,}504{,}323{,}636{,}296{,}573$ via the complete prime factorization $p_\star - 1 = 2^2 \cdot 3 \cdot 191 \cdot 330679 \cdot 4623629$ and primitive root $5$, together with the common-start ranks $(9,9) \mapsto 4$, $(5,10) \mapsto 5$, $(10,5) \mapsto 5$ and one-step staggered ranks $(8,8) \mapsto 4$, $(9,9) \mapsto 5$ for Proposition~\ref{prop:coboundary-arms};
\item the $31$ causal row-elimination certificates ($6{,}021$ derived rows) from Table~\ref{tab:seventeen-rows}, the border-span dimension bounds $4$ (at $p = 2$) and $2$ (at $p = 11$), and all three modulo-$p^2$ Schur-complement cotangent matrices of rank $6$ (dropping to rank $5$ when the arithmetic $p$-direction is omitted) in Proposition~\ref{prop:local-seeds};
\item the four-step swap decomposition in Lemma~\ref{lem:conjugation-orbit}, all $31 \times 31 = 961$ binary character-support separation pairs in Lemma~\ref{lem:families}, and cyclic-operator verification for all $80$ exact periodic characters of periods $2 \le k \le 5$ across both prime tuples $(11,29,181,311)$ and $(31,43,271,373)$ together with the codimension bounds of Table~\ref{tab:short-periods};
\item finite boundary tests of the three cone rules \eqref{eq:three-cones} on all $1 + 10 + 90 + 810 + 7{,}290 = 8{,}201$ freely reduced words of length at most $4$ in $F$, and full subgroup enumerations of $\Gamma_{160}$ (Proposition~\ref{prop:tower-and-160}(3)) and $J_0 \le S_7$ (Proposition~\ref{prop:perfect-168}).
\end{enumerate}

\emph{Formalization boundary.} No Lean certification of the interval or ideal theorems is claimed. Separate project developments contain the following background statements. Their sources were compared without a new Lean build.
\begin{itemize}
\item In Lean~4.37.1, \texttt{Census601.rank\_and\_bridge} concerns knots represented by the specified census diagram in either orientation. It gives both smooth bridge minima and ordinary and signed meridional ranks four for the knot group. This is a different group from the marked quotient used here.
\item In Lean~4.34.1, the namespace \texttt{Canonical.Theory.Boss} contains \texttt{rank\_square}, \texttt{rank\_meridian} and \texttt{meridianPair\_free}. These give $\mr(G,T_0)=2$, $\mr(G,\tau)\in\{3,4\}$ and freeness of a particular pair. In the shifted basis of Proposition~\ref{prop:tower-and-160}, the conjugating word $x_1^{-1}x_3^{-1}x_4$ is $a^{-1}b^{-1}$.
\item In Lean~4.37.1, \texttt{Projective601.markedPresentationEquiv} compares two two-generator presentations. With $s=T_0$ and $x=x_0$, eliminating $x_1,\ldots,x_4$ from the shifted presentation in Proposition~\ref{prop:tower-and-160} gives the source relation $x_5=x_4 x x_3^{-1} x_4$, where $x_i=s^i x s^{-i}$. This elimination is a separate paper observation. The Lean equivalence sends $s,x$ to $b_0,b_0^4 a_0$, and the source marked word $s x^{-1}s^2 x^{-1}s x s^{-3}$ to the conjugate by $b_0^3$ of $b_0^{-2}a_0^{-1}b_0^{-2}a_0^{-1}b_0a_0$. Conjugating back in the target gives the unshifted correspondence $b_0=T_0$, $a_0=T_0^{-1} x_0 T_0^{-3}$.
\end{itemize}

\appendix
\section{Replaying the elimination certificates}\label{sec:replay}
From the source archive root (containing \texttt{anc/rows.csv}), place the following listing in \texttt{replay.py} and run \texttt{python3 -B replay.py} with assertions enabled. The listing is also the literal text between the sole verbatim delimiters in \texttt{main.tex}. The data are comma-separated ASCII records. Each header gives a word, a characteristic ($0$ for integer arithmetic), a permutation and a row count. Each subsequent line starts with an input row index and $-1$, or with two translated earlier rows to be combined. Remaining entries eliminate against translated earlier rows. A translation is encoded by appending its five base-six digits to the prior row number. Row indices start at zero. The program recomputes the coefficients from Table~\ref{tab:seventeen-rows} and cancels the term leading in the second operand.

In the two surviving characteristics the border check uses monomial multiples through degree two after stripping common Laurent units. Its dictionary $R$ stores echelon rows, and \texttt{normal} reduces by them. To find additional relations on the five middle generators, reduce their products by each variable, eliminating among these products while carrying the original linear combinations. A zero remainder permits cancellation of the variable. Every added relation is therefore valid. The final tests give closure and the dimension bounds without assuming completeness of reduction. All dictionaries are local to a single run.
\begingroup\footnotesize
\begin{verbatim}
from itertools import combinations_with_replacement
from math import gcd, lcm, isqrt
assert __debug__
def plus(x,y):
    return tuple(a+b for a,b in zip(x,y))
def move(v,d):
    return {plus(m,d)+(m[5],):v[m] for m in v}
def striprow(v):
    return move(v,[-min(c) for c in list(zip(*v))[:5]])
def axby(a,x,b,y,p):
    z = {m:a*x.get(m,0)+b*y.get(m,0) for m in x.keys()|y.keys()}
    if p: z = {m:t%p for m,t in z.items()}
    return {m:t for m,t in z.items() if t}
def basis(i):
    return tuple(int(i==j) for j in range(5))
def inputs(w,perm):
    a,b,c,d,e = basis(int(w=='ab'))
    for i in range(4): a,b,c,d,e = c,d+a,e+b,-a,-b
    Z = (0,)*5
    X = []
    for i in range(11):
        X.append(tuple((a,b,c,d,e)[int(h)] for h in perm))
        a,b,c,d,e = -d,-e,a,b+d,c+e
    def row(i,j,k,h):
        return {Z+(i,):1, Z+(j,):-1, X[h]+(k,):1}
    if w=='ba':
        return ([row(i,i+2,i+1,i) for i in range(9)]+
                [row(i+2,i+3,i,i+2) for i in range(8)])
    return ([row(i+1,i+2,i,i+1) for i in range(9)]+
            [row(i,i+3,i+2,i) for i in range(8)])
def border(C,p):
    U = [basis(i) for i in range(5)]
    B = [(0,)*5+(i,) for i in range(4,9)]
    R = {}
    def key(m): return sum(m[:5]),m[:5],-m[5]
    def normal(x):
        for k in sorted(R,key=key,reverse=True):
            if k in x: x = axby(1,x,-x[k],R[k],p)
        return x
    def add(x):
        if not x: return
        x = striprow(x)
        n = 2-max(sum(m[:5]) for m in x)
        if n<0: return
        for s in combinations_with_replacement([(0,)*5]+U,n):
            d = tuple(map(sum,zip(*s))) if s else (0,)*5
            y = normal(move(x,d))
            if y:
                k = max(y,key=key)
                R[k] = axby(pow(y[k],-1,p),y,0,{},p)
    for x in C: add(x)
    while True:
        n = len(R)
        for k in sorted(R,key=key):
            y = normal({m:t for m,t in R[k].items() if m!=k})
            add(y|{k:1})
        for u in U:
            pivots = {}
            for k in B:
                x = {k:1}
                y = normal(move(x,u))
                while y:
                    j = max(y,key=key)
                    if j not in pivots:
                        pivots[j] = x,y
                        break
                    a,b = pivots[j]
                    x = axby(b[j],x,-y[j],a,p)
                    y = axby(b[j],y,-y[j],b,p)
                else: add(x)
        if len(R)==n: break
    for k in B:
        for u in U+[(0,)*5]:
            assert normal(move({k:1},u)).keys()<=set(B)
    assert len(set(B)-R.keys())==(4 if p==2 else 2)
def replay(w,p,perm,n,lines):
    rows,C = inputs(w,perm),[]
    D = 1
    def clean(x):
        nonlocal D
        x = striprow(x)
        if p: return {k:a%p for k,a in x.items() if a%p}
        g = gcd(*x.values())
        D = lcm(D,g)
        return {k:a//g for k,a in x.items()}
    def get(h):
        d = []
        for _ in range(5):
            h,v = divmod(h,6)
            d.insert(0,v)
        assert 0<=h<len(C)
        return move(C[h],d)
    def cancel(x,y):
        k = max(y,key=lambda m:(sum(m[:5]),*map(int.__neg__,m[4::-1]),-m[5]))
        assert x[k]*y[k]
        g = gcd(x[k],y[k])
        return clean(axby(y[k]//g,x,-(x[k]//g),y,p))
    for _ in range(n):
        i,j,*tail = map(int,next(lines).split(b','))
        x = clean(rows[i]) if j==-1 else cancel(get(i),get(j))
        for q in tail: x = cancel(x,get(q))
        assert x
        C.append(x)
    if (w,p) in [('ba',2),('ab',11)]: border(C,p)
    else:
        S = [next(iter(x))[5] for x in C if len(x)==1]
        assert any(i-j in (1,2) for i in S for j in S)
    return D
lines = iter(open('anc/rows.csv','rb').read().splitlines())
G = dict(ba=0,ab=0)
P = dict(ba=set(),ab=set())
N = 0
for header in lines:
    w,p,s,n = header.decode().split(',')
    p,n = int(p),int(n)
    assert w in G and sorted(s)==list('01234')
    d = replay(w,p,s,n,lines)
    N += n
    if p==0: G[w] = gcd(G[w],d)
    else:
        assert p>1 and all(p%i for i in range(2,isqrt(p)+1))
        P[w].add(p)
assert N==6021
for w,t in [('ba',2),('ab',11)]:
    print(w,sorted(P[w]))
    assert t in P[w] and G[w]>0
    for p in P[w]:
        assert G[w]%p==0
        while G[w]%p==0: G[w] //= p
    assert G[w]==1
\end{verbatim}
\endgroup

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}